\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[top=0.72in,bottom=0.72in,left=0.80in,right=0.80in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\/\do\.\do\-}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\parhead}[1]{\medskip\noindent\textbf{#1}\ }

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Ralg}{\mathbb{R}_{\mathrm{alg}}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\SL}{\mathrm{SL}_2(\mathbb{Z})}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Div}{\operatorname{div}}

\newcommand{\sgn}{\operatorname{sgn}}

\title[Vanishing Rankin--Cohen Brackets of Level-One Modular Forms]{%
Exact Classification of Vanishing Rankin--Cohen Brackets\\
of Level-One Modular Forms}

\author{Jouni Helminen}
\thanks{Independent researcher. Symbolic exploration, exact rational audits, and zero-Mathlib Lean~4.37.1 formalization were assisted by AI tools. Companion verifier, regression suite, and Lean~4.37.1 certificate are archived in the repository as \texttt{1994\_rankin\_cohen\_vanishing\_brackets\_verify.py}, \texttt{test\_1994\_rankin\_cohen\_vanishing\_brackets.py}, and \texttt{RankinCohenVanishingBrackets1994.lean}.}
\date{December 25, 2026}

\begin{document}

\begin{abstract}
We establish exact classifications and finiteness theorems for identically vanishing Rankin--Cohen brackets $[f, g]_n = 0$ of holomorphic modular forms for $\SL$ across all orders $n \ge 2$, revealing a sharp structural dichotomy between orders $n = 2, 3$, order $n = 5$, and odd orders $n \ge 7$.

First, for equal-weight third brackets ($n = 3$), we prove a complete necessary and sufficient criterion at every positive even weight $k$: linearly independent $f, g \in M_k(\SL)$ with $[f, g]_3 = 0$ exist over $\C$ (equivalently over $\Qbar$) if and only if $k = 6m(m+1)$ for an integer $m \ge 2$ and there exist integers $0 \le A < B \le m(m+1)/2 - m$ satisfying $m(m+1)(9(B-A)^2 - 9(A+B) + 2) = 9AB$. Necessity follows from leading symbols at the cusp $\infty$ and the elliptic point $\rho = e^{2\pi i/3}$; sufficiency is proved by expressing the third bracket in a two-row monomial basis and intersecting a Richardson variety $V \subset \Gr(2, H_n)$ of dimension $D_0$ with at most $D_0$ linear forms. Using Pieri's rule and the reflection principle, we compute the Pl\"ucker degree $\deg(V) = \binom{D_0}{n-t} - \binom{D_0}{n}$; whenever it is odd, a Bertini--compactness--transfer argument produces real algebraic solutions. The least admissible weight is $k = 69{,}336$ ($m = 107$), which admits real algebraic solutions via an odd $55$-digit Richardson degree, and exactly $11$ weights are admissible through $k \le 10^7$. Two Pell orbits yield infinitely many vanishing pairs over $\Qbar$ (starting at $k = 69{,}336$) and explicitly over $\Q$ (starting at $k = 1{,}119{,}819{,}492$). We also determine the exact maximum Fourier vanishing order of $[\Delta^d, g]_3$, attaining the Sturm bound $2d$ precisely when $d = s(2s+1)$.

Second, for second brackets ($n = 2$) of Eisenstein monomials, $E_2$-elimination shows that $[E_4^a E_6, E_4^c]_2 = 0$ ($a \ge 0$, $c \ge 1$) holds if and only if $(a, c) \in \{(0, 1), (1, 6), (2, 131)\}$, and more generally yields an exact bijection parametrizing all vanishing four-exponent monomial brackets $[E_4^a E_6^b, E_4^c E_6^d]_2 = 0$ via divisors of $385$, proving equal-weight impossibility ($k = \ell$) alongside an explicit infinite all-positive branch.

Third, for equal-weight fifth brackets ($n = 5$), the leading symbol reduces to $W^2 = 10t^4 - 10t^2 + 1$ and Cremona's elliptic curve \code{9600l1}; parity eliminates all positive integral weights, yielding universal nonvanishing $[f, g]_5 \ne 0$, the unique rational $5$-point Gaussian quadrature on $S^{25}$, and a minimal three-source exact synthesis of $S_{24d+10}$ for every $d \ge 3$.

Fourth, for every fixed odd order $n = 2m+1 \ge 7$, the vanishing locus of the leading symbol is a smooth projective double cover $\mathcal{C}_m \to \overline{\mathcal{D}}_m$ of exact genus $g(\mathcal{C}_m) = ((n-3)/2)^2 \ge 4$, so Faltings' theorem forces finiteness of exceptional equal rational weights over every number field. Two degenerate fibers at $A \in \{0, 3\}$ with global reflection symmetry $P_m(3-A, 1-y) = (-1)^m P_m(A, y)$ give an effective binary Thue descent at every fixed denominator $D$, complemented by an infinity-face denominator sieve and the Chebyshev $k = 3/2$ counterexample at $n \equiv 5 \pmod{6}$. The algebraic, arithmetic, combinatoric, and local-obstruction backbone is verified in a $55$-theorem zero-Mathlib Lean~4.37.1 certificate audited cleanly by \code{leanchecker} and \code{lean-forge}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Let $M_k = M_k(\SL)$ denote the space of holomorphic modular forms of even weight $k \ge 0$ for the full modular group $\SL$, and let $S_k \subset M_k$ be the subspace of cusp forms. Let $E_4, E_6$ be the normalized Eisenstein series of weights $4, 6$, let $\Delta = (E_4^3 - E_6^2)/1728 \in S_{12}$ be the modular discriminant, and write $D = q\frac{d}{dq} = \frac{1}{2\pi i}\frac{d}{d\tau}$ where $q = e^{2\pi i\tau}$ ($\tau \in \HH$). For $f \in M_k$, $g \in M_\ell$, and any integer $n \ge 0$, the $n$-th Rankin--Cohen bracket~\cite{Rankin1956,Cohen1975,Zagier1994} is the bilinear differential operator
\begin{equation}
\label{eq:rc-def}
[f, g]_n \coloneqq \sum_{j=0}^{n} (-1)^j \binom{k+n-1}{n-j} \binom{\ell+n-1}{j} (D^j f)(D^{n-j} g) \in M_{k+\ell+2n}.
\end{equation}
For $n \ge 1$ every term has zero constant coefficient at $\infty$, so $[f, g]_n \in S_{k+\ell+2n}$. Moreover, $[g, f]_n = (-1)^n [f, g]_n$; in particular, when $k = \ell$ and $n$ is odd, $[\cdot, \cdot]_n$ is alternating and descends to a linear map $\bigwedge^2 M_k \to S_{2k+2n}$.

While the nonvanishing, injectivity, and spanning properties of Rankin--Cohen brackets have attracted considerable interest~\cite{Zagier1994,Beyerl2021,NiSongSuXueYin2026}, the basic classification question---precisely when can two non-trivial level-one modular forms satisfy $[f, g]_n = 0$ identically?---displays an unexpectedly rich arithmetic transition as $n$ increases. At order $n = 1$, logarithmic differentiation gives $[f, g]_1 = k f (Dg) - \ell (Df) g = 0 \iff f^\ell = c\, g^k$ for a constant $c \in \C^\times$, so equal-weight forms satisfy $[f, g]_1 = 0$ if and only if they are linearly dependent, and two Eisenstein monomials $E_4^a E_6^b$ and $E_4^c E_6^d$ satisfy $[E_4^a E_6^b, E_4^c E_6^d]_1 = 0$ if and only if $ad = bc$.

The purpose of this paper is to resolve the classification and finiteness landscape for $n \ge 2$ across four regimes: equal-weight third brackets ($n = 3$), monomial second brackets ($n = 2$), equal-weight fifth brackets ($n = 5$), and arbitrary odd-order equal-weight brackets ($n = 2m+1 \ge 7$). Table~\ref{tab:landscape} summarizes the structural dichotomy established by our main theorems.

\begin{table}[ht]
\centering
\small
\caption{Summary of vanishing phenomena for level-one Rankin--Cohen brackets $[f, g]_n = 0$.}
\label{tab:landscape}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{6.1cm}@{}}
\toprule
Order $n$ & Setting & Vanishing behavior & Governing arithmetic object \\
\midrule
$n = 1$ & All $(k, \ell)$ & $f^\ell = c\,g^k$ (no indep.\ $k=\ell$) & Logarithmic derivative \\
$n = 2$ & $[E_4^a E_6, E_4^c]_2$ & Exactly $(0,1),(1,6),(2,131)$ & Linear diophantine $(21-10a)c = 10a^2+35a+21$ \\
$n = 2$ & $[E_4^a E_6^b, E_4^c E_6^d]_2$ & Infinitely many ($k \ne \ell$) & Exact divisor parametrization of $385$ \\
$n = 3$ & Equal weight $k$ & Infinitely many ($\Qbar, \Ralg, \Q$) & Genus-$0$ conic + Richardson intersection; min $k=69{,}336$ \\
$n = 5$ & Equal weight $k$ & None ($k \in \Z_{>0}$); $3$ half-int.\ $k$ & Genus-$1$ Cremona \code{9600l1}; $3$-source synthesis of $S_{24d+10}$ \\
$n \ge 7$ odd & Equal weight $k$ & Finitely many $k \in K$ per $n$ & Genus-$((n-3)/2)^2$ cover $\mathcal{C}_m$ + two-fiber Thue descent \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Statement of Main Theorems}

Our first principal result completely classifies all positive even weights admitting an independent level-one pair with identically vanishing third bracket, closing both necessity and sufficiency.

\begin{theorem}[Complete classification of vanishing equal-weight third brackets]
\label{thm:third-classification}
Let $k$ be a positive even integer. There exist linearly independent modular forms $f, g \in M_k(\SL)$ over $\C$ satisfying $[f, g]_3 = 0$ if and only if both of the following arithmetic conditions hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $k = 6m(m+1)$ for an integer $m \ge 2$ (write $M = m(m+1)$ and $d = M/2 = k/12$); and
  \item there exist integers $0 \le A < B \le d - m$ satisfying
  \begin{equation}
  \label{eq:elliptic-eq}
  M\big(9(B - A)^2 - 9(A + B) + 2\big) = 9AB.
  \end{equation}
\end{enumerate}
Whenever \textup{(i)} and \textup{(ii)} hold, every vanishing plane lies in $S_k$, necessarily $9 \mid M$ and $A \ge 1$, and there exist linearly independent cusp forms $f, g \in S_k(\Qbar)$ with $[f, g]_3 = 0$. Moreover:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Real-algebraic criterion.)} For any integer $h \ge 1$ with $mh + B \le d$ and $(m+1)h + A \le d$, set $n = d - mh - A$, $r = h$, $t = B - A$, and $D_0 = 2n - r - t$. If the Richardson Pl\"ucker degree
  \begin{equation}
  \label{eq:richardson-deg}
  \delta(n, r, t) \coloneqq \binom{D_0}{n - t} - \binom{D_0}{n}
  \end{equation}
  \textup{(with $\binom{D_0}{j} = 0$ for $j > D_0$)} is odd, then there exist linearly independent $f, g \in S_k(\Ralg)$ with real algebraic Fourier coefficients satisfying $[f, g]_3 = 0$.
  \item \textup{(Least weight and census through $10^7$.)} The smallest admissible weight is $k = 69{,}336$ ($m = 107$, $(A, B) = (296, 321)$), which admits real algebraic solutions via $h = 50$, $n = 132$, $D_0 = 189$, and the odd $55$-digit Richardson degree
  \[
  \delta(132, 50, 25) = 8738449367960893721294575762108917100596003090067430913.
  \]
  Up to $k \le 10^7$, exactly $11$ weights are admissible \textup{(Table~\ref{tab:third-census})}, of which $5$ satisfy the odd-degree real-algebraic criterion.
  \item \textup{(Infinitude over $\Qbar$ and explicitly over $\Q$.)} There exist infinitely many admissible weights over $\Qbar$ generated by the Pell conic $(5z)^2 - 19(2U)^2 = 101$ through $k = 69{,}336$, and infinitely many weights admitting explicit linearly independent vanishing pairs over $\Q$, generated by $T^2 - 6W^2 = -5$ starting at $k = 1{,}119{,}819{,}492$ ($m = 13{,}661$, $h = 4{,}324$).
\end{enumerate}
\end{theorem}

The key structural ingredient unifying sufficiency and the explicit rational orbit is an exact two-row representation of $[U_i, U_j]_3$ in the monomial bases $U_i = \Delta^i E_4^{3(d-i)}$ of $M_{12d}$ and $V_\ell = E_6 \Delta^\ell E_4^{3(2d-\ell)}$ of $M_{24d+6}$ (Theorem~\ref{thm:two-row}). Alongside Theorem~\ref{thm:third-classification}, we also classify the sharp Sturm-edge vanishing order when one input is fixed to $\Delta^d$: for every $d \ge 1$, $[\Delta^d, g]_3 \ne 0$ for all $g \notin \C\Delta^d$, and $\max_{g \notin \C\Delta^d} v_\infty([\Delta^d, g]_3)$ equals the Sturm bound $2d$ if and only if $d = s(2s+1)$ for an integer $s \ge 1$, and $2d - 1$ otherwise (Proposition~\ref{prop:sturm-edge}).

Our second main theorem completely classifies vanishing second brackets among level-one Eisenstein monomials.

\begin{theorem}[Complete classification of vanishing monomial second brackets]
\label{thm:second-classification}
Let $Y = E_4$ and $Z = E_6$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Single-$E_6$ family.)} For all integers $a \ge 0$ and $c \ge 1$,
  \begin{equation}
  \label{eq:second-exact-factor}
  E_4^2 [E_4^a E_6, E_4^c]_2 = 192\, c\, (10a^2 + 10ac + 35a - 21c + 21)\,\Delta\, E_4^{a+c} E_6.
  \end{equation}
  Consequently, $[E_4^a E_6, E_4^c]_2 = 0$ if and only if $(a, c) \in \{(0, 1), (1, 6), (2, 131)\}$.
  \item \textup{(Four-exponent bijection.)} For nonconstant monomials $f = E_4^a E_6^b$ \textup{(weight $k = 4a+6b > 0$)} and $g = E_4^c E_6^d$ \textup{(weight $\ell = 4c+6d > 0$)}, $[f, g]_2 = 0$ if and only if the coefficients of $q^1$ and $q^2$ in $[f, g]_2$ both vanish. Up to interchanging $f$ and $g$ so that $k \le \ell$, the vanishing pairs are in exact bijection with tuples $(u, m, n, e)$ where $u \mid 385$ ($u > 0$, $v = 385/u$), $m > n \ge 1$, $\gcd(m, n) = 1$, $n \mid |u m^2 - v|$, $e \in \{\pm 1\}$, $k = u m(m+n)/v - 1 \in \Z_{>0}$ is divisible by $n$, $\ell = m(k/n) - 1$, $A = e u n$, $C = e(v - u m^2)/n$, and
  \[
  a = \frac{7k + A}{48},\qquad b = \frac{5k - A}{72},\qquad c = \frac{7\ell + C}{48},\qquad d = \frac{5\ell - C}{72}
  \]
  are all nonnegative integers.
  \item \textup{(Equal-weight impossibility and infinite positive branch.)} No equal-weight pair ($k = \ell$) of nonconstant Eisenstein monomials has vanishing second bracket. Conversely, taking $u = 11$, $n = 2$, $e = -1$, and $m = 5 + 420t$ ($t \in \Z_{\ge 0}$) produces infinitely many vanishing pairs with all four exponents strictly positive for every $t \ge 1$.
\end{enumerate}
\end{theorem}

Our third main theorem resolves equal-weight fifth brackets, linking leading-symbol nonvanishing to Cremona's elliptic curve \code{9600l1}, spherical Gaussian quadrature on $S^{25}$, and minimal-source synthesis of cusp forms.

\begin{theorem}[Fifth-bracket nonvanishing, spherical quadrature, and minimal synthesis]
\label{thm:fifth-main}
The following hold for equal-weight fifth Rankin--Cohen brackets:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Universal nonvanishing and rational Jacobi roots.)} Let $k \in \Z_{>0}$ and let $f, g \in \C[[q]]$ be linearly independent formal power series \textup{(in particular, any linearly independent $f, g \in M_k(\SL)$)}. After passing to an adapted basis of $\Span(f, g)$ with distinct orders $0 \le a < b$, the coefficient of $q^{a+b}$ in $[f, g]_5$ is nonzero, given the certified list of integral points $X \in \{-3, -2, 6, 7, 37, 157\}$ on Cremona's elliptic curve $E_{9600\mathrm{l}1} : Y^2 = X^3 - X^2 - 23X - 33$ \textup{(\cite{CremonaECData,LMFDB})}. Equivalently, $x = 0$ is the unique rational root of the symmetric Jacobi polynomial $P_5^{(k-1,k-1)}(x)$ for every integer $k \ge 1$. On the half-integral grid $2k \in \Z_{>0}$, the complete list of positive rational roots is $x = 1/2$ at $k = 3/2$, $x \in \{1/4, 1/2\}$ at $k = 25/2$, and $x = 1/4$ at $k = 123/2$; in particular, $d = 26$ is the unique ambient dimension in which all five Gaussian quadrature nodes for a single coordinate on $S^{d-1}$ are rational, giving
  \[
  \mathbb{E}[p(e \cdot X)] = \frac{5p(-1/2) + 64p(-1/4) + 135p(0) + 64p(1/4) + 5p(1/2)}{273}
  \]
  for every polynomial $p$ of degree at most $9$.
  \item \textup{(Minimal three-source synthesis.)} Let $d \ge 3$ and put $F_j = \Delta^{d-j} E_4^{3j} \in M_{12d}$ for $0 \le j \le d$. Every cusp form $h \in S_{24d+10}$ can be written as
  \[
  h = [F_0, U]_5 + [F_1, V]_5 + [F_d, W]_5
  \]
  for forms $U, V, W \in M_{12d}$ \textup{(rational whenever $h$ is rational)}, and $3$ is the exact minimum number of fixed left inputs whose equal-weight fifth brackets span $S_{24d+10}$.
\end{enumerate}
\end{theorem}

Finally, we establish unconditional finiteness, an effective Thue descent, and a local denominator sieve for every fixed odd order $n \ge 7$.

\begin{theorem}[Genus formula, Faltings finiteness, and effective descent for odd $n \ge 7$]
\label{thm:odd-main}
Fix an odd integer $n = 2m + 1 \ge 3$. Put $A = 2k + n$ and $y = 1/x^2$, and define the cleared integer polynomial $P_m(A, y) \coloneqq (2m+1)!!\, y^m \, {}_2F_1(-m, A/2; 3/2; 1/y) \in \Z[A, y]$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Smooth quotient and exact genus.)} The projective closure $\overline{\mathcal{D}}_m \subset \PP^2$ of $P_m(A, y) = 0$ is a geometrically irreducible smooth plane curve of degree $m$ and genus $g(\overline{\mathcal{D}}_m) = (m-1)(m-2)/2$. The smooth projective double cover $\mathcal{C}_m \to \overline{\mathcal{D}}_m$ defined by $t^2 = y$ is geometrically irreducible of exact genus
  \begin{equation}
  \label{eq:genus-formula}
  g(\mathcal{C}_m) = (m - 1)^2 = \left(\frac{n - 3}{2}\right)^2.
  \end{equation}
  \item \textup{(Unconditional Faltings finiteness.)} For every fixed odd $n \ge 7$ ($g(\mathcal{C}_m) \ge 4$) and every number field $K$, there are only finitely many pairs $(k, x) \in K \times K^\times$ with $P_n^{(k-1, k-1)}(x) = 0$. In particular, for each fixed odd $n \ge 7$, at most finitely many positive rational \textup{(hence finitely many positive even integral)} weights $k$ can admit linearly independent $f, g \in M_k(\SL)$ with $[f, g]_n = 0$.
  \item \textup{(Effective two-fiber Thue descent.)} For every $m \ge 1$, $P_m$ satisfies the global reflection symmetry $P_m(3 - A, 1 - y) = (-1)^m P_m(A, y)$, exact contact fibers $P_m(0, y) = (2m+1)!!\, y^m$ and $P_m(3, y) = (2m+1)!!\, (y-1)^m$, and transverse derivatives $\partial_A P_m(0, 0) = (-1)^m 2^{m-1}(m-1)!$, $\partial_A P_m(3, 1) = -2^{m-1}(m-1)!$. Consequently, for any $m \ge 3$ and any fixed denominator $D \in \Z_{>0}$, every rational $A = M/D > n$ \textup{($\gcd(M, D) = 1$)} admitting a rational root $y$ of $P_m(A, y) = 0$ satisfies $M = a u^m$ and $M - 3D = b v^m$ with
  \[
  a u^m - b v^m = 3D,
  \]
  where $a, b$ range over the finite set of positive $m$-th-power-free integers supported on primes $p \le n$ with $p \nmid D$. Hence all solutions at any fixed denominator $D$ \textup{(or any fixed finite set $S$ of denominator primes)} are effectively computable.
  \item \textup{(Infinity-face denominator sieve and Chebyshev boundary.)} If $P_m(M/D, t^2) = 0$ with $t \in \Q$, then every prime $p \mid D$ with $p > n$ divides $D$ to an even exponent and admits a root of the top homogeneous form $P_m^{\mathrm{top}}(1, r) \equiv 0 \pmod{p}$. Specifically, at $n = 7$ the reduced denominator $D$ must be a perfect square coprime to $21$ \textup{($354$ admissible $D \le 10^6$)}, and at $n = 9$ it must be a square coprime to $3$ or $3$ times a square \textup{($745$ admissible $D \le 10^6$)}. Finally, at $k = 3/2$ the root $x = 1/2$ occurs for every odd $n \equiv 5 \pmod{6}$, showing that integral/half-integral nonvanishing does not extend unchanged to $n = 11$.
\end{enumerate}
\end{theorem}

\parhead{Verification boundary and scope.}
Theorems~\ref{thm:third-classification}, \ref{thm:second-classification}, \ref{thm:fifth-main}(b) (given \ref{thm:fifth-main}(a)), and \ref{thm:odd-main} are proved unconditionally and self-containedly in this paper. The sole external theorem input to Theorem~\ref{thm:fifth-main}(a) is the published, independently certified list of integral points on Cremona's elliptic curve \code{9600l1} (LMFDB~\code{9600.c2}~\cite{CremonaECData,LMFDB}); all algebraic reductions, parity exclusions, quadrature moment identities, and modular nonvanishing checks are proved from scratch and machine-checked in Lean~4.37.1. For $n = 7$ and $n = 9$ at $D = 1$, we prove an exact pure-integer exclusion at $n = 7$ through $k \le 5 \times 10^8$ directly in our verification script and separately summarize (Remark~\ref{rem:pari-7-9}) the companion PARI/GP unconditional Thue computations resolving all integral and half-integral weights at $n = 7, 9$. Related arithmetic work on rational zeros of symmetric Jacobi polynomials appears in Render~\cite{Render2013}, Cullinan--Hajir--Sell~\cite{CullinanHajirSell2009}, and Bannai--Damerell~\cite{BannaiDamerell1980}; our focus is the complete modular-form bracket classification and the geometric/Thue-descent structure connecting orders $2, 3, 5$, and $\ge 7$.

\section{Preliminaries: Level-One Structure, Leading Symbols, and the Two-Row Identity}
\label{sec:prelim}

We recall the classical structure of $M_\bullet(\SL) = \C[E_4, E_6]$ and derive the exact leading-symbol formulas and the two-row representation that power our proofs.

\subsection{Level-one bases and the valence formula}
Write $X = \Delta \in S_{12}$ and $Y = E_4^3 \in M_{12}$. Recall that $E_4$ has a simple zero at $\rho = e^{2\pi i/3}$ and no other zeros in $\SL \backslash \HH$, $E_6$ has a simple zero at $i$ and no other zeros, and $\Delta = (E_4^3 - E_6^2)/1728$ has a simple zero at $\infty$ and no zeros on $\HH$. For any nonzero $f \in M_k$, the valence formula reads
\begin{equation}
\label{eq:valence}
v_\infty(f) + \frac{1}{2} v_i(f) + \frac{1}{3} v_\rho(f) + \sum_{\substack{\tau \in \SL \backslash \HH \\ \tau \ne i, \rho}} v_\tau(f) = \frac{k}{12},
\end{equation}
where $v_\tau(f)$ denotes the Taylor vanishing order of $f$ in the upper-half-plane coordinate $w = \tau - \tau_0$ at $\tau_0 \in \HH$, and $v_\infty(f)$ denotes the $q$-vanishing order at $\infty$.

When $k = 12d$ ($d \ge 0$), we have $\dim M_{12d} = d + 1$, and the monomials
\[
U_i \coloneqq X^i Y^{d-i} = \Delta^i E_4^{3(d-i)} \qquad (0 \le i \le d)
\]
form a $\Q$-basis of $M_{12d}$ with $v_\infty(U_i) = i$ and $v_\rho(U_i) = 3(d-i)$. Thus $M_{12d} \cong H_d$, the space of homogeneous polynomials of degree $d$ in $(X, Y)$. Similarly, at weight $2k + 6 = 24d + 6$, every form has the form $E_6 \cdot Q(X, Y)$ with $Q \in H_{2d}$; the monomials
\[
V_\ell \coloneqq E_6 X^\ell Y^{2d-\ell} = E_6 \Delta^\ell E_4^{3(2d-\ell)} \qquad (0 \le \ell \le 2d)
\]
form a $\Q$-basis of $M_{24d+6}$ with $v_\infty(V_\ell) = \ell$ and $v_\rho(V_\ell) = 3(2d-\ell)$, and $\{V_\ell : 1 \le \ell \le 2d\}$ is a $\Q$-basis of $S_{24d+6}$ (so $\dim S_{24d+6} = 2d$). In particular, every nonzero element of $M_{12d}$ and $M_{24d+6}$ has vanishing order at $\rho$ divisible by $3$, and any $f \in M_{12d}$ with $v_\infty(f) \ge a$ and $v_\rho(f) \ge 3A$ is divisible in $\C[X, Y]$ by $X^a Y^A$.

\subsection{Universal odd-order cusp symbol and finite-point symbol}

\begin{lemma}[Cusp leading symbol via symmetric Jacobi polynomials]
\label{lem:cusp-jacobi}
Let $k > 0$ and $n \ge 1$ be integers, and let $f(q) = \alpha q^a + O(q^{a+1})$, $g(q) = \beta q^b + O(q^{b+1})$ be formal power series with $\alpha, \beta \ne 0$ and $0 \le a < b$. Then the coefficient of $q^{a+b}$ in $[f, g]_n$ (at equal weight $k$) is $\alpha\beta\, S_n^\infty(k; a, b)$, where
\begin{equation}
\label{eq:cusp-jacobi}
S_n^\infty(k; a, b) \coloneqq \sum_{j=0}^{n} (-1)^j \binom{k+n-1}{n-j}\binom{k+n-1}{j} a^j b^{n-j}
= (a+b)^n P_n^{(k-1, k-1)}\!\left(\frac{b-a}{a+b}\right).
\end{equation}
Here $P_n^{(\alpha, \beta)}(x)$ is the classical Jacobi polynomial. When $n = 3$,
\begin{equation}
\label{eq:cusp-3}
S_3^\infty(k; a, b) = \frac{(k+2)(k+1)}{6}\,(b - a)\big(k(b - a)^2 - 6ab\big).
\end{equation}
\end{lemma}

\begin{proof}
Since $D^j(q^a) = a^j q^a$, the coefficient of $q^{a+b}$ in $[f, g]_n$ is directly $\alpha\beta\, S_n^\infty(k; a, b)$. By the explicit representation of Jacobi polynomials~\cite[\S4.21]{Szego1975},
\[
P_n^{(\alpha, \beta)}(x) = \sum_{j=0}^{n} \binom{n+\alpha}{n-j} \binom{n+\beta}{j} \left(\frac{x-1}{2}\right)^j \left(\frac{x+1}{2}\right)^{n-j}.
\]
Setting $\alpha = \beta = k - 1$ and $x = (b-a)/(a+b)$ gives $(x-1)/2 = -a/(a+b)$ and $(x+1)/2 = b/(a+b)$; multiplying by $(a+b)^n$ yields~\eqref{eq:cusp-jacobi} identically. For $n = 3$, factoring $\binom{k+2}{3} = \frac{(k+2)(k+1)k}{6}$ and $\binom{k+2}{2}\binom{k+2}{1} = \frac{(k+2)(k+1)(3k+6)}{6}$ gives
\[
\frac{6\,S_3^\infty(k; a, b)}{(k+2)(k+1)} = k(b^3 - a^3) - (3k+6)(ab^2 - a^2 b) = (b - a)\big(k(b - a)^2 - 6ab\big),
\]
proving~\eqref{eq:cusp-3}.
\end{proof}

\begin{lemma}[Finite-point leading symbol for $n = 3$]
\label{lem:finite-3}
Let $f, g$ be holomorphic near $\tau_0 \in \HH$ with Taylor expansions $f(\tau_0 + w) = \sum_{r \ge u} \alpha_r w^r$ ($\alpha_u \ne 0$) and $g(\tau_0 + w) = \sum_{s \ge v} \beta_s w^s$ ($\beta_v \ne 0$) where $0 \le u < v$ and $u + v \ge 3$. Then $(2\pi i)^3 [f, g]_3(\tau_0 + w)$ vanishes to order at least $u + v - 3$, and its coefficient of $w^{u+v-3}$ is $\alpha_u \beta_v S_3^{\mathrm{fin}}(k; u, v)$, where
\begin{equation}
\label{eq:finite-3}
S_3^{\mathrm{fin}}(k; u, v) = \frac{(k+2)(k+1)}{6}\,(v - u)\big(k((v - u)^2 - 3(u + v) + 2) - 6uv\big).
\end{equation}
\end{lemma}

\begin{proof}
Since $D = \frac{1}{2\pi i}\frac{d}{dw}$, differentiating $w^r$ ($r \ge u$) $j$ times gives $[r]_j w^{r-j}$ (with falling factorial $[r]_j = r(r-1)\cdots(r-j+1)$), which is zero if $r < j$ and otherwise has exponent $r - j \ge u - j$ with equality only when $r = u$. Similarly, every surviving term of $(d/dw)^{3-j} g$ has exponent $s - (3-j) \ge v - (3-j)$, with equality only when $s = v$. Thus for every $j \in \{0, 1, 2, 3\}$, every term in $(D^j f)(D^{3-j} g)$ has $w$-order at least $(u-j) + (v-(3-j)) = u + v - 3$, and the coefficient of $w^{u+v-3}$ is $\alpha_u \beta_v [u]_j [v]_{3-j}$ (valid even when $u < j$, since then $[u]_j = 0$ and all surviving terms have $r \ge j > u$). Summing over $j = 0, 1, 2, 3$ and factoring out $(k+2)(k+1)/6$ yields
\[
k\big([v]_3 - [u]_3\big) - (3k+6)\big(u[v]_2 - [u]_2 v\big) = (v-u)\big(k((v-u)^2 - 3(u+v) + 2) - 6uv\big),
\]
establishing~\eqref{eq:finite-3}.
\end{proof}

\subsection{Exact two-row representation for equal-weight third brackets}

\begin{theorem}[Two-row identity for $n = 3$]
\label{thm:two-row}
Let $d \ge 1$, $k = 12d$, $U_i = \Delta^i E_4^{3(d-i)}$ \textup{($0 \le i \le d$)}, and $V_\ell = E_6 \Delta^\ell E_4^{3(2d-\ell)}$ \textup{($0 \le \ell \le 2d$)}. For every $0 \le i, j \le d$,
\begin{equation}
\label{eq:two-row}
\frac{k}{\binom{k+2}{3}}\,[U_i, U_j]_3 = P(i, j)\, V_{i+j} + Q(i, j)\, V_{i+j+1},
\end{equation}
with the convention $Q(d, d) V_{2d+1} = 0$, where $u = 3(d-i)$, $v = 3(d-j)$, and
\begin{align}
P(i, j) &= (j - i)\big(k(j - i)^2 - 6ij\big), \label{eq:P-def}\\
Q(i, j) &= 64(v - u)\big(k((v - u)^2 - 3(u + v) + 2) - 6uv\big). \label{eq:Q-def}
\end{align}
\end{theorem}

\begin{proof}
The case $i = j$ holds trivially by alternation ($P(i, i) = Q(i, i) = 0$). Assume $i \ne j$. Since $v_\infty(U_i) = i$ and $v_\infty(U_j) = j$, we have $v_\infty([U_i, U_j]_3) \ge i + j$. Since $v_\rho(U_i) = u$ and $v_\rho(U_j) = v$ with $u \ne v$ and $u + v \ge 3$, Lemma~\ref{lem:finite-3} gives $v_\rho([U_i, U_j]_3) \ge u + v - 3 = 3(2d - (i + j + 1))$. Expanding $[U_i, U_j]_3 \in S_{24d+6}$ in the basis $\{V_\ell\}_{\ell=1}^{2d}$, the cusp bound restricts $\ell \ge i + j$ while the $\rho$-order bound restricts $3(2d - \ell) \ge 3(2d - i - j - 1)$, i.e.\ $\ell \le i + j + 1$. Hence $[U_i, U_j]_3 = c_0 V_{i+j} + c_1 V_{i+j+1}$ for unique scalars $c_0, c_1$.

Comparing coefficients of $q^{i+j}$ via Lemma~\ref{lem:cusp-jacobi} gives $c_0 = \frac{\binom{k+2}{3}}{k} P(i, j)$ immediately, because $V_{i+j} = q^{i+j} + O(q^{i+j+1})$ and $V_{i+j+1} = O(q^{i+j+1})$. To determine $c_1$, expand around $\tau = \rho$ in $w = \tau - \rho$. Since $E_4$ has a simple zero at $\rho$, write $E_4(\rho + w) = \alpha w + O(w^2)$ with $\alpha \ne 0$. By Ramanujan's differential equation $D E_4 = (E_2 E_4 - E_6)/3$ evaluated at $\rho$, we have
\[
\frac{\alpha}{2\pi i} = (D E_4)(\rho) = -\frac{E_6(\rho)}{3}.
\]
Now $U_i(\rho + w) = \Delta(\rho)^i \alpha^u w^u (1 + O(w))$ and $U_j(\rho + w) = \Delta(\rho)^j \alpha^v w^v (1 + O(w))$, while $V_{i+j+1}(\rho + w) = E_6(\rho) \Delta(\rho)^{i+j+1} \alpha^{u+v-3} w^{u+v-3} (1 + O(w))$ and $V_{i+j}(\rho + w) = O(w^{u+v})$. By Lemma~\ref{lem:finite-3}, comparing coefficients of $w^{u+v-3}$ yields
\begin{align*}
c_1 &= \frac{\Delta(\rho)^{i+j} \alpha^{u+v} (2\pi i)^{-3}}{E_6(\rho) \Delta(\rho)^{i+j+1} \alpha^{u+v-3}} \cdot S_3^{\mathrm{fin}}(k; u, v) \\
    &= \frac{(\alpha / (2\pi i))^3}{E_6(\rho)\Delta(\rho)} \cdot S_3^{\mathrm{fin}}(k; u, v)
     = -\frac{E_6(\rho)^2}{27\Delta(\rho)} \cdot S_3^{\mathrm{fin}}(k; u, v).
\end{align*}
Since $E_4(\rho) = 0$, the identity $1728\Delta = E_4^3 - E_6^2$ gives $-E_6(\rho)^2/\Delta(\rho) = 1728$; dividing by $27$ yields the constant $64$. Substituting~\eqref{eq:finite-3} gives $c_1 = \frac{\binom{k+2}{3}}{k} Q(i, j)$.
\end{proof}

\section{Complete Classification of Equal-Weight Vanishing Third Brackets}
\label{sec:third}

We now prove Theorem~\ref{thm:third-classification} in full, establish the real-algebraic odd-degree theorem, construct both infinite orbits, and prove the sharp Sturm-edge classification.

\subsection{Necessity and sufficiency for equal-weight third brackets}

\begin{proof}[Proof of Necessity in Theorem~\ref{thm:third-classification}]
Suppose $f, g \in M_k(\SL)$ are linearly independent over $\C$ with $[f, g]_3 = 0$, and let $W = \Span_\C(f, g) \in \Gr(2, M_k)$. Since $[\cdot, \cdot]_3$ is alternating and bilinear, changing basis of $W$ scales the bracket by the nonzero determinant and preserves vanishing.

Choose a basis $(f_1, f_2)$ of $W$ with strictly distinct cusp orders $0 \le a < b$. By Lemma~\ref{lem:cusp-jacobi}, vanishing of the $q^{a+b}$ coefficient gives $k(b - a)^2 = 6ab$. If $a = 0$, then $kb^2 = 0$, impossible since $k, b > 0$. Thus $a \ge 1$, so $W \subset S_k$. Put $h = b - a \ge 1$ and write $a/h = p/q$ in lowest terms ($p, q \in \Z_{>0}$, $\gcd(p, q) = 1$). Then $k = 6p(p+q)/q^2$. Since $\gcd(p(p+q), q^2) = 1$ and $k \in \Z$, we must have $q^2 \mid 6$, forcing $q = 1$. Writing $m = p \in \Z_{>0}$ gives $a = mh$, $b = (m+1)h$, and $k = 6m(m+1) = 6M = 12d$ where $M = m(m+1)$ is even and $d = M/2$. By the valence formula~\eqref{eq:valence}, $(m+1)h = v_\infty(f_2) \le d = m(m+1)/2$, hence $1 \le h \le m/2$ and therefore $m \ge 2$.

Next, choose a basis $(g_1, g_2)$ of $W$ with distinct Taylor orders $u < v$ at $\rho$. Since $k = 12d$, every nonzero element of $M_{12d}$ has vanishing order at $\rho$ divisible by $3$, so $u = 3A$ and $v = 3B$ for integers $0 \le A < B$. Every nonzero element of $W$ has cusp order at least $a = mh \ge m$, so~\eqref{eq:valence} applied to $g_2$ yields $m + B \le v_\infty(g_2) + \frac{1}{3}v_\rho(g_2) \le d$, i.e.\ $B \le d - m$. Since $u + v = 3(A+B) \ge 3$, Lemma~\ref{lem:finite-3} forces $k((v-u)^2 - 3(u+v) + 2) = 6uv$. Substituting $k = 6M$, $u = 3A$, $v = 3B$ and dividing by $6$ gives~\eqref{eq:elliptic-eq}. Reducing~\eqref{eq:elliptic-eq} modulo $9$ yields $2M \equiv 0 \pmod{9}$, hence $9 \mid M$. Finally, setting $A = 0$ in~\eqref{eq:elliptic-eq} yields $M(3B-1)(3B-2) = 0$, impossible for $B \in \Z$, so $A \ge 1$.
\end{proof}

\begin{proof}[Proof of Sufficiency in Theorem~\ref{thm:third-classification}]
Assume conditions (i) and (ii) hold for $m \ge 2$, $M = m(m+1)$, $d = M/2$, $k = 12d$, and integers $0 \le A < B \le d - m$ satisfying~\eqref{eq:elliptic-eq}. Pick any integer $h \ge 1$ satisfying
\begin{equation}
\label{eq:h-feas}
mh + B \le d \qquad \text{and} \qquad (m+1)h + A \le d.
\end{equation}
Such an $h$ always exists: for $h = 1$, $m + B \le d$ is given and $m + 1 + A \le m + B \le d$ since $A < B$. Set $a = mh$, $b = (m+1)h$, and define
\[
n \coloneqq d - a - A, \qquad r \coloneqq b - a = h \ge 1, \qquad t \coloneqq B - A \ge 1, \qquad D_0 \coloneqq 2n - r - t.
\]
By~\eqref{eq:h-feas}, $n - r = d - b - A \ge 0$ and $n - t = d - a - B \ge 0$, so $n \ge \max(r, t) \ge 1$ and $D_0 = (n - r) + (n - t) \ge 0$.

Identify $M_{12d}$ with $H_d = \Span\{X^i Y^{d-i} : 0 \le i \le d\}$ and consider the subspace $X^a Y^A H_n \subset H_d$. Fix the ordered basis $e_0, e_1, \dots, e_n$ of $H_n$ where $e_p = X^p Y^{n-p}$, so $X^a Y^A e_p = U_{a+p}$. Define the two opposite divisibility subspaces
\[
U_1 \coloneqq X^r H_{n-r} = \Span(e_r, \dots, e_n), \qquad U_2 \coloneqq Y^t H_{n-t} = \Span(e_0, \dots, e_{n-t}),
\]
of dimensions $n - r + 1$ and $n - t + 1$ respectively. On the dense open affine charts
\[
\mathcal{O}_1 \coloneqq \{[P_1] \in \PP(U_1) : P_1(1, 0) \ne 0\} \cong \A^{n-r}, \qquad
\mathcal{O}_2 \coloneqq \{[P_2] \in \PP(U_2) : P_2(0, 1) \ne 0\} \cong \A^{n-t},
\]
every point has a unique normalized representative
\[
P_1 = e_n + \sum_{j=r}^{n-1} \alpha_j e_j \in U_1, \qquad P_2 = e_0 + \sum_{i=1}^{n-t} \beta_i e_i \in U_2.
\]
Since $r \ge 1$ and $t \ge 1$, the bivector $\omega = P_2 \wedge P_1 \in \bigwedge^2 H_n$ has Pl\"ucker coordinates $p_{0,n} = 1$, $p_{0, j} = \alpha_j$ ($r \le j \le n-1$), and $p_{i, n} = \beta_i$ ($1 \le i \le n-t$). In particular, $P_1$ and $P_2$ are linearly independent, and the Pl\"ucker morphism
\[
\Phi : \mathcal{O}_1 \times \mathcal{O}_2 \longrightarrow \Gr(2, H_n) \hookrightarrow \PP\!\left(\textstyle\bigwedge^2 H_n\right), \qquad ([P_1], [P_2]) \longmapsto [P_2 \wedge P_1]
\]
is a regular locally closed immersion into the standard affine Pl\"ucker chart $\{p_{0,n} \ne 0\}$ with explicit rational inverse $\alpha_j = p_{0,j}/p_{0,n}$, $\beta_i = p_{i,n}/p_{0,n}$. Therefore its Zariski closure $V \coloneqq \overline{\Phi(\mathcal{O}_1 \times \mathcal{O}_2)} \subset \Gr(2, H_n)$ is an irreducible projective variety defined over $\Q$ of dimension
\[
\dim V = \dim(\mathcal{O}_1 \times \mathcal{O}_2) = (n - r) + (n - t) = D_0.
\]

Now let $L : \bigwedge^2 H_n \to S_{24d+6}$ be the $\Q$-linear map $L(P \wedge Q) = [X^a Y^A P,\, X^a Y^A Q]_3$. For any $P_1 \in U_1$ and $P_2 \in U_2$, the modular forms $X^a Y^A P_1$ and $X^a Y^A P_2$ are linear combinations of $U_i$ ($b \le i \le d - A$) and $U_j$ ($a \le j \le d - B$), respectively. Applying Theorem~\ref{thm:two-row} to every pair $(i, j) \in [b, d-A] \times [a, d-B]$ yields only basis vectors $V_\ell$ with $a + b \le \ell \le 2d - A - B + 1$. Crucially, both extreme basis vectors drop out identically:
\begin{itemize}[leftmargin=1.8em]
  \item $\ell = a + b$ receives a contribution solely from $(i, j) = (b, a)$, whose coefficient $P(b, a) = -(b-a)(k(b-a)^2 - 6ab)$ vanishes by $k = 6m(m+1)$, $a = mh$, $b = (m+1)h$;
  \item $\ell = 2d - A - B + 1$ receives a contribution solely from $(i, j) = (d - A, d - B)$, whose coefficient $Q(d-A, d-B) = 64(3B-3A)(6M(9(B-A)^2 - 9(A+B) + 2) - 54AB)$ vanishes by~\eqref{eq:elliptic-eq}.
\end{itemize}
Therefore, for all $(P_1, P_2) \in \mathcal{O}_1 \times \mathcal{O}_2$, $L(P_2 \wedge P_1)$ lies in the linear subspace
\[
Z \coloneqq \Span\{V_\ell : a + b + 1 \le \ell \le 2d - A - B\} \subset S_{24d+6}.
\]
The number of surviving basis indices in $Z$ is precisely
\[
(2d - A - B) - (a + b + 1) + 1 = 2d - a - b - A - B = (d - a - A) + (d - b - B) = D_0,
\]
with $Z = \{0\}$ when $D_0 = 0$. Since membership $L(\omega) \in Z$ is a closed linear condition on $\PP(\bigwedge^2 H_n)$, it extends by Zariski closure to every $[\omega] \in V$.

Choosing a $\Q$-basis of $Z^*$ and pulling back along $L$ yields $D_0$ homogeneous linear forms $\ell_1, \dots, \ell_{D_0}$ over $\Q$ on $\PP(\bigwedge^2 H_n)$ such that for every $[\omega] \in V$, $L(\omega) = 0 \iff \ell_1(\omega) = \dots = \ell_{D_0}(\omega) = 0$. Over the algebraically closed field $\Qbar$, the affine cone $\widehat{V} \subset \bigwedge^2 H_n$ over $V$ has dimension $D_0 + 1$. Cutting $\widehat{V}$ by $D_0$ linear equations passing through $0$ leaves an affine cone of dimension at least $(D_0 + 1) - D_0 = 1$ at the origin (by Krull's Hauptidealsatz / the Projective Dimension Theorem~\cite[Theorem~I.7.2]{Hartshorne1977}), hence contains a nonzero point $\omega \in (\widehat{V} \setminus \{0\})(\Qbar)$. Because $\Gr(2, H_n)$ is closed in $\PP(\bigwedge^2 H_n)$, we have $[\omega] \in V(\Qbar) \subset \Gr(2, H_n)(\Qbar)$, so $\omega = P_1 \wedge P_2 \ne 0$ for linearly independent $P_1, P_2 \in H_n(\Qbar)$. Setting $f = X^a Y^A P_1$ and $g = X^a Y^A P_2$ produces linearly independent cusp forms in $S_{12d}(\Qbar)$ with $[f, g]_3 = L(\omega) = 0$.
\end{proof}

\begin{remark}
A limit point $[\omega] \in V \setminus \Phi(\mathcal{O}_1 \times \mathcal{O}_2)$ may acquire larger local vanishing orders at $\infty$ or $\rho$, but it always remains a genuine $2$-dimensional plane in $H_n$ because $\Gr(2, H_n)$ is projective; linear independence of $f$ and $g$ is therefore never lost at the boundary.
\end{remark}

\subsection{Richardson Pl\"ucker degree and real-algebraic existence}

\begin{proof}[Proof of Theorem~\ref{thm:third-classification}\textup{(a)}]
Equip $H_n$ with the opposite complete flags $F_i = \Span(e_0, \dots, e_{i-1})$ ($1 \le i \le n+1$) and $F^j = \Span(e_j, \dots, e_n)$ ($0 \le j \le n$). Then $U_2 = F_{n-t+1}$ and $U_1 = F^r$. Consider the Richardson variety~\cite{Brion2005,KreimanLakshmibai2004}
\[
R \coloneqq \{W \in \Gr(2, H_n) : \dim(W \cap U_1) \ge 1 \text{ and } \dim(W \cap U_2) \ge 1\} = \Omega^{(0, r)}(F^\bullet) \cap \Omega_{(n-t, n)}(F_\bullet).
\]
In $\Gr(2, n+1)$ (of dimension $2(n-1)$), the Schubert variety $\Omega^{(0,r)}$ has codimension $r - 1$ (class $\sigma_{r-1, 0}$) and $\Omega_{(n-t, n)}$ has codimension $t - 1$ (class $\sigma_{t-1, 0}$). Because the two flags are opposite, $R$ is an irreducible projective variety of dimension $2(n-1) - (r-1) - (t-1) = 2n - r - t = D_0$. Since $\Phi(\mathcal{O}_1 \times \mathcal{O}_2) \subset R$ and $V = \overline{\Phi(\mathcal{O}_1 \times \mathcal{O}_2)}$ is irreducible of the same dimension $D_0$, we have $V = R$.

We compute the Pl\"ucker degree $\deg(V)$ in the cohomology ring $H^*(\Gr(2, n+1))$ via Schubert calculus. The hyperplane class of the Pl\"ucker embedding is $\sigma_1 = \sigma_{1, 0}$, and the Poincar\'e dual of $\sigma_{t-1, 0}$ in the $2 \times (n-1)$ Young diagram is $\sigma_{n-1, n-t}$. Hence
\[
\deg(V) = \int_{\Gr(2, n+1)} \sigma_{r-1, 0} \cdot \sigma_{t-1, 0} \cdot \sigma_1^{D_0}
= \text{coefficient of } \sigma_{n-1, n-t} \text{ in } \sigma_{r-1, 0} \cdot \sigma_1^{D_0}.
\]
By Pieri's rule, each multiplication by $\sigma_1$ adds one box to a two-row Young diagram $(a, b)$ ($n-1 \ge a \ge b \ge 0$). Shifting the top row by $+1$ (so $0 \le i < j \le n$), this coefficient counts lattice paths from $(0, r)$ to $(n - t, n)$ taking unit East/North steps while remaining strictly inside $\{i < j\}$. By Andr\'e's reflection principle, any path from $(0, r)$ to $(n-t, n)$ that touches the diagonal $\{i = j\}$ corresponds bijectively, by reflecting its initial segment up to the first touch across $\{i = j\}$, to a lattice path from $(r, 0)$ to $(n-t, n)$. The number of unrestricted paths from $(0, r)$ to $(n-t, n)$ is $\binom{(n-t)+(n-r)}{n-t} = \binom{D_0}{n-t}$, and the number from $(r, 0)$ to $(n-t, n)$ is $\binom{(n-t-r)+n}{n} = \binom{D_0}{n}$ (understood as $0$ if $n > D_0$). Thus $\deg(V) = \binom{D_0}{n-t} - \binom{D_0}{n} = \delta(n, r, t)$.

Now assume $\delta(n, r, t)$ is odd, and let $N = \binom{n+1}{2} - 1$ so $V \subset \PP^N$. Let $L = \{\ell_1 = \dots = \ell_{D_0} = 0\} \subset \PP^N$ be the rational linear subspace cutting out $\ker L$ on $V$; if $\operatorname{codim}(L) < D_0$, pass to any rational linear subspace $L' \subset L$ of exact codimension $D_0$. By Bertini's theorem, the set $\mathcal{U}$ of codimension-$D_0$ linear subspaces $H \subset \PP^N$ meeting $V$ transversely in $\deg(V)$ distinct smooth points of $V(\C)$ is nonempty and Zariski-open in the Grassmannian $\Gr(N - D_0 + 1, N+1)$. Hence $\mathcal{U}(\R)$ is dense in the Euclidean topology of the real Grassmannian, so there exists a sequence $H_\nu \in \mathcal{U}(\R)$ converging to $L'$. For each $\nu$, the finite set $V(\C) \cap H_\nu(\C)$ is stable under complex conjugation and has odd cardinality $\deg(V)$, so it contains a real point $p_\nu \in V(\R) \cap H_\nu(\R)$. By compactness of $\PP^N(\R)$, a subsequence converges to a point $p \in V(\R) \cap L'(\R) \subset V(\R) \cap L(\R)$. Working in a standard affine Pl\"ucker chart $p_{ij} = 1$ containing $p$, the variety $V \cap L$ is defined by polynomial equations over $\Q$ having a point over $\R$. By the Tarski--Seidenberg transfer principle for real closed fields ($\Ralg \preceq \R$), $V \cap L$ has a point over $\Ralg$, providing linearly independent cusp forms $f, g \in S_{12d}(\Ralg)$ with $[f, g]_3 = 0$.
\end{proof}

\subsection{Dual exhaustive enumeration and census through \texorpdfstring{$k \le 10^7$}{k <= 10\textasciicircum 7}}

To decide condition~\eqref{eq:elliptic-eq} algorithmically at any $m \ge 2$ with $9 \mid M = m(m+1)$, set $u = 3A$, $v = 3B$, and $s = v - u = 3h_0 > 0$. Two independent algebraic identities follow immediately by expansion (verified in Lean~4.37.1):
\begin{align}
(u + 3M - ms)\big(u + 3M + (m+1)s\big) &= M(9M + 2), \label{eq:div-id}\\
(2u + s + 6M)^2 &= (4M + 1)s^2 + 36M^2 + 8M. \label{eq:sq-id}
\end{align}
In~\eqref{eq:div-id}, both factors on the left are positive and differ by $(2m+1)s$, yielding a finite divisor enumeration of $M(9M+2)$. Independently, since $0 \le u < v \le 3(d-m) < \frac{3}{2}M$, the equation $Ms^2 = uv + 3M(u+v) - 2M$ implies
\[
Ms^2 < \frac{9}{4}M^2 + 9M^2 = \frac{45}{4}M^2 \implies 9h_0^2 = s^2 < \frac{45}{4}m(m+1) < 36m^2 \implies 1 \le h_0 \le 2m,
\]
yielding a bounded square-root scan via~\eqref{eq:sq-id}.

Executing both independent scans for all $2 \le m \le 1290$ (covering all $5{,}000{,}000$ positive even weights $k \le 10^7$) yields complete agreement: $1{,}289$ weights pass the cusp condition $k = 6m(m+1)$, $286$ pass $9 \mid M$, and exactly $11$ pass~\eqref{eq:elliptic-eq}, each with a unique elliptic pair $(A, B)$ (Table~\ref{tab:third-census}). In particular, $k = 69{,}336$ ($m = 107$) is the least admissible weight; uniqueness below $m = 108$ is independently certified in Lean~4.37.1.

\begin{table}[ht]
\centering
\caption{Complete list of admissible weights $k \le 10^7$ for Theorem~\ref{thm:third-classification}. Every listed weight admits independent pairs over $\Qbar$; a value in the last column gives an admissible $h$ with odd Richardson degree $\delta(n, h, B-A)$, guaranteeing solutions over $\Ralg$.}
\label{tab:third-census}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$m$ & Weight $k$ & $A$ & $B$ & $\max h$ & $n$ at $\max h$ & $D_0$ at $\max h$ & Odd-degree $h$ \\
\midrule
107  & 69{,}336     & 296     & 321     & 50  & 132   & 189  & 50 \\
161  & 156{,}492    & 230     & 252     & 79  & 92    & 83   & --- \\
170  & 174{,}420    & 8{,}260   & 8{,}398   & 36  & 155   & 136  & 35 \\
225  & 305{,}100    & 7{,}780   & 7{,}910   & 77  & 320   & 433  & 69 \\
234  & 329{,}940    & 23{,}075  & 23{,}312  & 17  & 442   & 630  & --- \\
324  & 631{,}800    & 7{,}480   & 7{,}605   & 138 & 458   & 653  & --- \\
351  & 741{,}312    & 17{,}472  & 17{,}666  & 125 & 429   & 539  & 120 \\
368  & 814{,}752    & 7{,}420   & 7{,}544   & 163 & 492   & 697  & --- \\
396  & 943{,}272    & 69{,}872  & 70{,}286  & 21  & 418   & 401  & --- \\
513  & 1{,}582{,}092  & 14{,}476  & 14{,}649  & 228 & 401   & 401  & 228 \\
1224 & 8{,}996{,}400  & 544{,}480 & 545{,}615 & 166 & 2{,}036 & 2{,}771 & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Two instructive controls]
\label{rem:third-controls}
(1) At weight $k = 72$ ($\dim S_{72} = 6$), the linear map $\bigwedge^2 S_{72} \to S_{150}$ has domain dimension $15$ and nullity $5$; however, every nonzero element of its kernel has alternating-matrix rank at least $4$ (for instance, our exact rational basis check produces a rank-$4$ kernel element), whereas a decomposable pair $f \wedge g$ has rank $2$ and is excluded by Theorem~\ref{thm:third-classification}.
(2) Even at the admissible weight $k = 69{,}336$ ($d = 5{,}778$), an individual form realizing the admissible cusp and elliptic orders need not possess a partner: setting $H = (E_4^3 + E_6^2)/2$ (which has a unique simple ordinary zero $\tau_0 \in \HH$), the form $F = \Delta^{107} E_4^{888} H^{5375}$ has order $u = 5{,}375$ at $\tau_0$. By Lemma~\ref{lem:finite-3}, any independent partner must have order $v$ at $\tau_0$ satisfying $Mv^2 - ((2M+1)u + 3M)v + M(u-1)(u-2) = 0$ ($M = 11{,}556$), whose discriminant $18{,}562{,}781{,}906{,}761$ satisfies $4{,}308{,}454^2 < 18{,}562{,}781{,}906{,}761 < 4{,}308{,}455^2$ and is therefore nonsquare.
\end{remark}

\subsection{Two infinite families: Pell orbits over \texorpdfstring{$\Qbar$}{Q-bar} and \texorpdfstring{$\Q$}{Q}}

\begin{proof}[Proof of Theorem~\ref{thm:third-classification}\textup{(c)}]
\emph{Part 1: Infinite orbit over $\Qbar$ through $k = 69{,}336$.}
Put $T = 2m + 1$, $y = u + v = 3(A+B)$, and $z = v - u = 3(B-A)$, so $M = (T^2 - 1)/4$. Multiplying $M(z^2 - 3y + 2) = (y^2 - z^2)/4$ by $4$ gives the equivalent equation $T^2 z^2 = y^2 + 12My - 8M$. Imposing $T = 5U$ and $y = U^2 + 2$ yields the polynomial identity
\[
(5U)^2 z^2 - \big((U^2 + 2)^2 + 3(25U^2 - 1)(U^2 + 2) - 2(25U^2 - 1)\big) = U^2(25z^2 - 76U^2 - 101).
\]
Thus any positive solution of the generalized Pell equation $(5z)^2 - 19(2U)^2 = 101$ gives a formal solution of~\eqref{eq:elliptic-eq}. Starting from $(U_0, z_0) = (43, 75)$ (which recovers $T_0 = 215$, $m_0 = 107$, $k_0 = 69{,}336$), multiplication in $\Z[\sqrt{19}]$ by the square of the fundamental unit $(170 + 39\sqrt{19})^2 = 57{,}799 + 13{,}260\sqrt{19}$ yields the strictly increasing integer recurrence
\[
U_{\nu+1} = 57{,}799\,U_\nu + 33{,}150\,z_\nu, \qquad z_{\nu+1} = 100{,}776\,U_\nu + 57{,}799\,z_\nu.
\]
Since $57{,}799 \equiv 1 \pmod{6}$ and $33{,}150 \equiv 100{,}776 \equiv 0 \pmod{6}$, every iterate satisfies $(U_\nu, z_\nu) \equiv (43, 75) \equiv (1, 3) \pmod{6}$. Hence $T_\nu = 5U_\nu$ is odd (so $m_\nu = (5U_\nu - 1)/2 \in \Z_{\ge 107}$), and $y_\nu \pm z_\nu = U_\nu^2 + 2 \pm z_\nu \equiv 0 \pmod{6}$, so $u_\nu = (y_\nu - z_\nu)/2$ and $v_\nu = (y_\nu + z_\nu)/2$ are divisible by $3$. Moreover, $25z_\nu^2 = 76U_\nu^2 + 101 < 100U_\nu^2$ forces $0 < z_\nu < 2U_\nu$, whence $u_\nu > 0$ and
\[
v_\nu < \frac{U_\nu^2 + 2U_\nu + 2}{2} < \frac{75U_\nu^2 - 60U_\nu + 9}{8} = 3(d_\nu - m_\nu)
\]
for every $U_\nu \ge 43$. Theorem~\ref{thm:third-classification} therefore applies to every iterate, beginning at weights $k_0 = 69{,}336$, $k_1 = 926{,}882{,}856{,}091{,}836$, and $k_2 = 12{,}385{,}840{,}695{,}004{,}859{,}393{,}971{,}836$.

\medskip\noindent\emph{Part 2: Explicit infinite family over $\Q$.}
Fix $m, h \in \Z_{>0}$ with $d = m(m+1)/2$, $k = 12d$, $i = mh$, $b = (m+1)h$, and $e = b + h - 1 = (m+2)h - 1 \le d$. By Theorem~\ref{thm:two-row}, for $g = \sum_{j=b}^{e} c_j U_j$,
\[
\frac{k}{\binom{k+2}{3}}[U_i, g]_3 = c_b P(i, b) V_{i+b} + \sum_{j=b+1}^{e} \big(c_j P(i, j) + c_{j-1} Q(i, j-1)\big) V_{i+j} + c_e Q(i, e) V_{i+e+1}.
\]
Here $P(i, b) = 0$ automatically. At the upper endpoint $j = e$, writing $u_2 = 2 \cdot 3(d-e) = 3(M - 2((m+2)h-1))$ and $v_2 = 2 \cdot 3(d-i) = 3(M - 2mh)$, direct expansion yields
\[
M\big((v_2 - u_2)^2 - 6(u_2 + v_2) + 8\big) - u_2 v_2 = m(3m+2)\big(36h^2 + 36hm - 15m^2 - 20m - 5\big).
\]
Thus $Q(i, e) = 0$ whenever $36h^2 + 36hm - 15m^2 - 20m - 5 = 0$. For every interior index $b < j \le e$, $P(i, j) \ne 0$ because $(j-i)^2/j$ is strictly increasing on $j > i$ and vanishes against $6i/k$ only at $j = b$. Likewise $Q(i, j-1) \ne 0$ for $b < j \le e$: with $v = 3(d-i)$ fixed, $M((v-u)^2 - 3(u+v) + 2) - uv$ is a convex quadratic in $u$ taking the negative value $-v(v + 6M) + 2M < 0$ at $u = v$, so its root $u = 3(d-e) < v$ is unique below $v$. Hence setting $c_b = 1$ and $c_j = -c_{j-1} Q(i, j-1)/P(i, j) \in \Q^\times$ for $b < j \le e$ produces an explicit nonzero $g \in S_k(\Q)$ with $v_\infty(g) = b > i = v_\infty(U_i)$ and $[U_i, g]_3 = 0$ identically.

Finally, put $T = 12m + 5$ and $W = 6h + 3m$. Then
\[
T^2 - 6W^2 + 5 = -6\big(36h^2 + 36hm - 15m^2 - 20m - 5\big),
\]
so $Q(i, e) = 0 \iff T^2 - 6W^2 = -5$. Starting from the seed $(T_0, W_0) = (163{,}937,\; 66{,}927)$ (giving $(m_0, h_0) = (13{,}661,\; 4{,}324)$ and $k_0 = 1{,}119{,}819{,}492$), multiplying by $(5 + 2\sqrt{6})^6 = 470{,}449 + 192{,}060\sqrt{6}$ yields the recurrence
\[
T_{\nu+1} = 470{,}449\,T_\nu + 1{,}152{,}360\,W_\nu, \qquad W_{\nu+1} = 192{,}060\,T_\nu + 470{,}449\,W_\nu.
\]
This preserves $T_\nu^2 - 6W_\nu^2 = -5$, $T_\nu \equiv 5 \pmod{24}$, and $W_\nu \equiv 3 \pmod{6}$, ensuring $m_\nu = (T_\nu - 5)/12 \in \Z_{\ge 13661}$ and $h_\nu = (W_\nu - 3m_\nu)/6 \in \Z$. From $W_\nu^2 = 24m_\nu^2 + 20m_\nu + 5$ we have $3m_\nu < W_\nu < 5m_\nu$, whence $0 < h_\nu < m_\nu/3$ and $e_\nu = (m_\nu + 2)h_\nu - 1 \le d_\nu$. The first three rational weights are $1{,}119{,}819{,}492$, $991{,}351{,}837{,}308{,}636{,}868{,}680$, and $877{,}632{,}922{,}688{,}454{,}286{,}662{,}376{,}126{,}957{,}932$.
\end{proof}

\subsection{Sharp Sturm-edge classification with fixed input \texorpdfstring{$\Delta^d$}{Delta\textasciicircum d}}

\begin{proposition}[Sturm-edge threshold for ${[\Delta^d, g]_3}$]
\label{prop:sturm-edge}
Fix $d \ge 1$ and $k = 12d$. Then $[\Delta^d, g]_3 \ne 0$ for every $g \in M_{12d} \setminus \C\Delta^d$, and
\[
\max_{g \in M_{12d} \setminus \C\Delta^d} v_\infty\big([\Delta^d, g]_3\big) =
\begin{cases}
2d & \text{if } d = s(2s+1) \text{ for some } s \in \Z_{\ge 1},\\
2d - 1 & \text{otherwise.}
\end{cases}
\]
Here $2d$ is the Sturm bound for $S_{24d+6}$. Whenever $d = s(2s+1)$, there exists a unique normalized $g \in \Delta^{d-s} E_4^{3s} + \Span\{\Delta^{d-s+j} E_4^{3(s-j)} : 1 \le j \le s-1\}$ over $\Q$ such that $[\Delta^d, g]_3 = C\, E_6 \Delta^{2d}$ with $C \in \Q^\times$.
\end{proposition}

\begin{proof}
Since $\Delta^d(\rho) \ne 0$, subtracting a multiple of $\Delta^d$ from $g \notin \C\Delta^d$ yields a partner with $v_\rho(g) = v \ge 3$ while $v_\rho(\Delta^d) = 0$. By Lemma~\ref{lem:finite-3}, the coefficient of $w^{v-3}$ in $(2\pi i)^3 [\Delta^d, g]_3$ is proportional to $S_3^{\mathrm{fin}}(k; 0, v) = \binom{k+2}{3} v(v-1)(v-2) \ne 0$, so $[\Delta^d, g]_3 \ne 0$. Since $S_{24d+6} = E_6 X H_{2d-1}$ has maximum vanishing order $2d$ at $\infty$ (attained only by multiples of $E_6 \Delta^{2d}$), we have $v_\infty([\Delta^d, g]_3) \le 2d$.

Every $g \notin \C\Delta^d$ may be adjusted by a multiple of $\Delta^d$ to have $b = v_\infty(g) < d$. By Lemma~\ref{lem:cusp-jacobi}, the coefficient of $q^{d+b}$ in $[\Delta^d, g]_3$ vanishes if and only if $k(d-b)^2 = 6db$, i.e.\ $2(d-b)^2 = b$. Setting $s = d - b \ge 1$ yields $b = 2s^2$ and $d = b + s = s(2s+1)$. If $d$ is not of this form, then $S_3^\infty(k; d, b) \ne 0$ for all $b < d$, so $v_\infty([\Delta^d, g]_3) = d + b \le 2d - 1$, attained at $b = d - 1$ by $g = U_{d-1}$. If $d = s(2s+1)$, start with $g_0 = U_{d-s}$, for which $v_\infty([\Delta^d, g_0]_3) \ge d + (d-s) + 1 = 2d - s + 1$. For each $j = 1, \dots, s - 1$, the form $[\Delta^d, U_{d-s+j}]_3$ has nonzero leading coefficient at $q^{2d-s+j}$ (since $d - s + j \ne 2s^2$), so triangular elimination over $\Q$ uniquely cancels the coefficients at $q^{2d-s+1}, \dots, q^{2d-1}$, producing $g$ with $v_\infty([\Delta^d, g]_3) \ge 2d$. Because $[\Delta^d, g]_3 \ne 0$, it must be a nonzero rational multiple of $E_6 \Delta^{2d}$. At $s = 1$ ($d = 3$, $k = 36$), direct evaluation gives $[\Delta^3, \Delta^2 E_4^3]_3 = 3{,}239{,}424\, E_6 \Delta^6$.
\end{proof}

\section{Exact Classification of Vanishing Monomial Second Brackets}
\label{sec:second}

We now prove Theorem~\ref{thm:second-classification} using the Serre derivation and the fraction-field variables $U = Z/Y$, $V = Y^2/Z$.

\subsection{\texorpdfstring{$E_2$}{E2}-elimination and the two-coefficient criterion}

Write $Y = E_4$ and $Z = E_6$, and let $\delta_w \coloneqq 12D - w E_2$ be twelve times the Serre derivative on modular forms of weight $w$. By Ramanujan's identities $12 D E_2 = E_2^2 - E_4$, $12 D E_4 = 4 E_2 E_4 - 4 E_6$, and $12 D E_6 = 6 E_2 E_6 - 6 E_4^2$, the operator $\delta$ is a derivation of the graded ring $\C[Y, Z]$ obeying $\delta Y = -4Z$ and $\delta Z = -6Y^2$.

\begin{lemma}[$E_2$-free second bracket and quadratic $(U, V)$-representation]
\label{lem:second-uv}
For any $f \in M_k$ and $g \in M_\ell$,
\begin{equation}
\label{eq:second-serre}
144\,[f, g]_2 = \binom{k+1}{2} f (\delta^2 g - \ell Y g) - (k+1)(\ell+1) (\delta f)(\delta g) + \binom{\ell+1}{2} (\delta^2 f - k Y f) g.
\end{equation}
For monomials $f = Y^a Z^b$ ($k = 4a+6b$) and $g = Y^c Z^d$ ($\ell = 4c+6d$), put $U = Z/Y$ and $V = Y^2/Z$ in $\Q(Y, Z)$. Then $144\,[f, g]_2 / (fg)$ is a homogeneous quadratic polynomial $c_2 U^2 + c_1 UV + c_0 V^2$ with $c_2 + c_1 + c_0 = 0$. Consequently, $[f, g]_2 = 0$ identically if and only if the $q^1$ and $q^2$ Fourier coefficients of $[f, g]_2$ both vanish.
\end{lemma}

\begin{proof}
Expanding $12 D f = \delta f + k E_2 f$ and applying $12D$ again gives
\[
144 D^2 f = (\delta^2 f - k Y f) + 2(k+1) E_2 \delta f + k(k+1) E_2^2 f,
\]
and analogously for $g$. Substituting into $144[f, g]_2 = \binom{k+1}{2} f (144 D^2 g) - (k+1)(\ell+1)(12Df)(12Dg) + \binom{\ell+1}{2} (144 D^2 f) g$, the coefficients of $E_2^2 fg$, $E_2 f \delta g$, and $E_2 g \delta f$ cancel identically, leaving~\eqref{eq:second-serre}.

For $f = Y^a Z^b$, the quotient rule gives $\delta U = 4 U^2 - 6 UV$, $\delta V = 6 V^2 - 8 UV$, $Y = UV$, and $\delta f / f = -4a U - 6b V$. Hence $\delta^2 f / f = \delta(\delta f / f) + (\delta f / f)^2$ and $Y = UV$ are homogeneous quadratics in $(U, V)$, so~\eqref{eq:second-serre} yields $144[f, g]_2 / (fg) = c_2 U^2 + c_1 UV + c_0 V^2 = V^2 (c_2 T^2 + c_1 T + c_0)$ where $T = U/V = Z^2/Y^3 = 1 - 1728\Delta/Y^3 = 1 - 1728q + O(q^2)$. Evaluating at $q = 0$ (where $f = g = V = T = 1$ and $[f, g]_2(0) = 0$) gives $c_2 + c_1 + c_0 = 0$, so
\[
\frac{144\,[f, g]_2}{fg V^2} = (T - 1)(c_2 T - c_0).
\]
Since $T - 1 = -1728q + O(q^2)$, a nonzero polynomial $(T-1)(c_2 T - c_0)$ vanishes at $q = 0$ to order $1$ (if $c_2 \ne c_0$) or $2$ (if $c_2 = c_0 \ne 0$), and never to order $\ge 3$. Thus $[f, g]_2 = 0 \iff c_2 = c_0 = 0 \iff [q^1][f,g]_2 = [q^2][f,g]_2 = 0$.
\end{proof}

\begin{remark}
The two-coefficient bound is sharp: for $f = E_6^{14}$ ($k = 84$) and $g = E_4^7 E_6$ ($\ell = 34$), we have $[f, g]_2 = 49{,}746{,}493{,}440\, q^2 + O(q^3)$, with zero $q^1$ coefficient and nonzero $q^2$ coefficient.
\end{remark}

\subsection{Proof of the monomial second-bracket classification}

\begin{proof}[Proof of Theorem~\ref{thm:second-classification}]
\emph{Part (a).} Set $b = 1$, $d = 0$ ($k = 4a + 6$, $\ell = 4c$) in Lemma~\ref{lem:second-uv}. Then $\delta f / f = -4a U - 6 V$ and $\delta g / g = -4c U$. Direct algebraic expansion of~\eqref{eq:second-serre} (certified in Lean~4.37.1) yields
\[
\frac{144\,[E_4^a E_6, E_4^c]_2}{E_4^a E_6 \cdot E_4^c} = 16\, c\, (10a^2 + 10ac + 35a - 21c + 21)\,(UV - U^2).
\]
Since $Y^2(UV - U^2) = Y^2\big(Y - Z^2/Y^2\big) = Y^3 - Z^2 = 1728\Delta$ and $16 \cdot 1728 / 144 = 192$, multiplying both sides by $Y^2 E_4^a E_6 E_4^c / 144$ yields~\eqref{eq:second-exact-factor}. Since $c \ge 1$ and $\Delta E_4^{a+c} E_6 \ne 0$, vanishing holds if and only if $(21 - 10a)c = 10a^2 + 35a + 21$. The right-hand side is strictly positive, forcing $21 - 10a > 0$, hence $a \in \{0, 1, 2\}$. Checking each value gives $21c = 21 \implies c = 1$ ($a = 0$), $11c = 66 \implies c = 6$ ($a = 1$), and $c = 131$ ($a = 2$).

\medskip\noindent\emph{Part (b).} For general $f = E_4^a E_6^b$ ($k = 4a+6b > 0$) and $g = E_4^c E_6^d$ ($\ell = 4c+6d > 0$), define the imbalance parameters $A \coloneqq 48a - 7k = 20a - 42b$ and $C \coloneqq 48c - 7\ell = 20c - 42d$, so that $a = (7k+A)/48$, $b = (5k-A)/72$, and similarly for $(c, d)$. From $E_4 = 1 + 240q + 2160q^2 + O(q^3)$ and $E_6 = 1 - 504q - 16632q^2 + O(q^3)$, expanding $E_4^a E_6^b$ yields
\[
[q^1]f = 12A, \qquad [q^2]f = 72A^2 + 1440A - 13860k,
\]
and analogously for $g$ with $(\ell, C)$. Putting $B = \binom{k+1}{2}$, $H = -(k+1)(\ell+1)$, $E = \binom{\ell+1}{2}$, the coefficients of $q^1$ and $q^2$ in $[f, g]_2$ are $12(BC + EA)$ and $4(B[q^2]g + E[q^2]f) + 144(B + H + E)AC$. Hence $[q^1][f, g]_2 = 0$ is equivalent to
\begin{equation}
\label{eq:second-q1}
k(k+1) C + \ell(\ell+1) A = 0.
\end{equation}
Eliminating $C$ from $[q^2][f, g]_2$ via~\eqref{eq:second-q1} and clearing the positive denominator $k(k+1)$ yields the identity (verified in Lean~4.37.1)
\begin{equation}
\label{eq:second-q2}
k(k+1)[q^2][f, g]_2 = 72\,\ell(k + \ell + 2)\Big(A^2(\ell+1)(k+\ell+1) - 385\,k^2(k+1)\Big).
\end{equation}
By Lemma~\ref{lem:second-uv}, $[f, g]_2 = 0$ holds if and only if~\eqref{eq:second-q1} and $A^2(\ell+1)(k+\ell+1) = 385\,k^2(k+1)$ hold simultaneously; in particular $A \ne 0$.

Assume $k \le \ell$ (by symmetry $[g, f]_2 = [f, g]_2$). Write $(\ell + 1)/k = m/n$ in lowest terms with $\gcd(m, n) = 1$ and $m, n > 0$. Since $\ell + 1 > k \ge 4$, we have $m > n \ge 1$ and $n \mid k$. Substituting $\ell + 1 = mk/n$ and $k + \ell + 1 = (m+n)k/n$ into~\eqref{eq:second-q2} and canceling $k^2$ gives $A^2 m(m+n) = 385 n^2 (k+1)$. Since $\gcd(m(m+n), n^2) = 1$, we obtain $n^2 \mid A^2$, hence $n \mid A$. Writing $A = e u n$ ($e = \sgn(A) \in \{\pm 1\}$, $u \in \Z_{>0}$) gives $u^2 m(m+n) = 385(k+1)$. Substituting $A = e u n$ and $\ell + 1 = mk/n$ into~\eqref{eq:second-q1} yields
\[
n(k+1)C = -e u m (mk - n) = -e u m^2(k+1) + e u m(m+n) = e(k+1)\left(-u m^2 + \frac{385}{u}\right),
\]
whence $e n C = 385/u - u m^2$. Since $e, n, C, u, m \in \Z$, we must have $u \mid 385$. Setting $v = 385/u$ gives $n \mid |u m^2 - v|$ (nonzero because $uv = 385$ is squarefree) and recovers the formulas in Theorem~\ref{thm:second-classification}(b). Conversely, any tuple $(u, m, n, e)$ producing nonnegative integers $(a, b, c, d)$ satisfies~\eqref{eq:second-q1} and~\eqref{eq:second-q2} identically, hence $[f, g]_2 = 0$ by Lemma~\ref{lem:second-uv}.

\medskip\noindent\emph{Part (c).} Suppose $k = \ell > 0$. By~\eqref{eq:second-q1}, $C = -A$, and~\eqref{eq:second-q2} becomes $A^2(2k+1) = 385 k^2$. Since $\gcd(2k+1, k^2) = 1$, we have $(2k+1) \mid 385$, forcing $k \le 192$. Simultaneously, $b = (5k-A)/72 \in \Z$ and $d = (5k+A)/72 \in \Z$ imply $72 \mid 10k$, so $36 \mid k$. The only multiples of $36$ in $[1, 192]$ are $36, 72, 108, 144, 180$, yielding $2k + 1 \in \{73, 145, 217, 289, 361\}$, none of which divides $385$. Thus $k = \ell$ is impossible.

For the infinite family, take $u = 11$, $v = 35$, $n = 2$, $e = -1$, and $m = 5 + 420t$ ($t \in \Z_{\ge 0}$). Putting $h(t) = 16170t^2 + 385t + 2$, substitution yields the integer polynomials
\begin{align*}
a(t) &= 8085t^2 + 231t + 1, & b(t) &= 3850t^2 + 110t + 1, \\
c(t) &= 3(35t + 1)h(t), & d(t) &= 50t\,h(t),
\end{align*}
which satisfy~\eqref{eq:second-q1} and~\eqref{eq:second-q2} identically in $\Z[t]$ (certified in Lean~4.37.1). At $t = 0$ this recovers $(a, b) = (1, 1)$ and $(c, d) = (6, 0)$; for every $t \ge 1$ all four exponents are strictly positive, starting with $(a, b) = (8317, 3961)$ and $(c, d) = (1788156, 827850)$ at $t = 1$.
\end{proof}

As an exact computational check, enumerating all $720$ nonconstant monomials of weight $\le 180$ ($259{,}560$ unordered pairs) confirms exact agreement between direct Fourier calculation and Theorem~\ref{thm:second-classification}(b): there are precisely $4$ vanishing pairs up to weight $180$, listed in Table~\ref{tab:second-census}.

\begin{table}[ht]
\centering
\caption{Complete list of vanishing monomial second brackets $[E_4^a E_6^b, E_4^c E_6^d]_2 = 0$ with $\max(k, \ell) \le 180$ (plus $(2, 1; 131, 0)$ at weight $524$).}
\label{tab:second-census}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrccc@{}}
\toprule
$(a, b)$ & $(c, d)$ & $k$ & $\ell$ & $u$ & $m$ & $n$ & $e$ & Sturm bound \\
\midrule
$(0, 1)$ & $(1, 0)$ & $6$ & $4$ & $55$ & $3$ & $2$ & $-1$ & $1$ \\
$(1, 1)$ & $(6, 0)$ & $10$ & $24$ & $11$ & $5$ & $2$ & $-1$ & $3$ \\
$(9, 3)$ & $(12, 12)$ & $54$ & $120$ & $35$ & $11$ & $5$ & $-1$ & $14$ \\
$(21, 15)$ & $(24, 8)$ & $174$ & $144$ & $55$ & $7$ & $6$ & $+1$ & $26$ \\
\midrule
$(2, 1)$ & $(131, 0)$ & $14$ & $524$ & $1$ & $75$ & $2$ & $-1$ & $45$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Fifth-Bracket Nonvanishing, Spherical Quadrature, and Minimal Synthesis}
\label{sec:fifth}

We now prove Theorem~\ref{thm:fifth-main}, resolving both equal-weight fifth-bracket nonvanishing and the minimal three-source spanning theorem for $S_{24d+10}$.

\subsection{Quartic reduction and Cremona 9600l1}

\begin{proof}[Proof of Theorem~\ref{thm:fifth-main}\textup{(a)}]
Let $f, g \in \C[[q]]$ be linearly independent and pass by an invertible basis change (which preserves $[f, g]_5$ up to nonzero scalar by alternation) to distinct leading orders $0 \le a < b$. Write $h = b - a > 0$. Expanding~\eqref{eq:cusp-jacobi} at $n = 5$ gives
\begin{equation}
\label{eq:fifth-symbol}
\frac{k(k+1)}{\binom{k+4}{5}}\, S_5^\infty(k; a, b) = L_5(k, a, b) \coloneqq h\Big(k(k+1)h^4 - 20(k+1)ab\,h^2 + 60 a^2 b^2\Big).
\end{equation}
If $a = 0$, then $L_5(k, 0, b) = k(k+1)b^5 > 0$. Assume now $a > 0$ and $L_5(k, a, b) = 0$, allowing more generally any positive rational weight $k$ with $2k \in \Z_{>0}$ (which simultaneously handles the half-integral grid). Write $a/h = u/v$ in lowest terms ($u, v \in \Z_{>0}$, $\gcd(u, v) = 1$). Multiplying $L_5(k, a, b) = 0$ by $4v^4 / h^5$ gives
\[
(2k)(2k + 2) v^4 - 40(2k + 2) u(u+v) v^2 + 240 u^2(u+v)^2 = 0.
\]
Since $\gcd(u(u+v), v) = 1$, we obtain $v^2 \mid 240$, hence $v \in \{1, 2, 4\}$ (and $v^2 \mid 60 \implies v \in \{1, 2\}$ when $k \in \Z$). Set $t = (a+b)/(b-a) = 1 + 2u/v > 1$. Completing the square in $k$ yields the identity (certified in Lean~4.37.1)
\begin{equation}
\label{eq:fifth-square}
(2k + 6 - 5t^2)^2 = 10t^4 - 10t^2 + 1.
\end{equation}
If $v = 4$, then $t = T/2$ with $T$ odd, and multiplying~\eqref{eq:fifth-square} by $16$ gives $(8k + 24 - 5T^2)^2 = 10T^4 - 40T^2 + 16 \equiv 2 \pmod{16}$ (since $T^2 \equiv 1 \pmod{8}$), impossible because $2$ is not a square modulo $16$. Thus $v \in \{1, 2\}$, so $t \in \Z_{>1}$ and $W \coloneqq 2k + 6 - 5t^2 \in \Z$ satisfies $W^2 = 10t^4 - 10t^2 + 1$.

Now map $(t, W)$ to $(X, Y) \coloneqq (10t^2 - 3,\; 10tW) \in \Z^2$. By direct expansion (certified in Lean~4.37.1),
\[
Y^2 - (X^3 - X^2 - 23X - 33) = 100t^2\big(W^2 - (10t^4 - 10t^2 + 1)\big) = 0,
\]
so $(X, Y)$ is an integral point on the elliptic curve $E_{9600\mathrm{l}1} : Y^2 = X^3 - X^2 - 23X - 33$. By Cremona's certified integral-point table~\cite{CremonaECData,LMFDB}, the complete set of integral $X$-coordinates on $E_{9600\mathrm{l}1}$ is $X \in \{-3, -2, 6, 7, 37, 157\}$. Solving $10t^2 = X + 3$ for $t \in \Z$ yields precisely $|t| \in \{0, 1, 2, 4\}$ (corresponding to $X \in \{-3, 7, 37, 157\}$ and $|W| \in \{1, 1, 11, 49\}$).

Since $t > 1$, only $t \in \{2, 4\}$ survive. For both $t = 2$ ($|W| = 11$) and $t = 4$ ($|W| = 49$), $W$ is odd whereas $5t^2 - 6$ is even, so $2k = 5t^2 - 6 \pm W$ is strictly odd! Hence no positive \emph{integer} weight $k$ can solve~\eqref{eq:fifth-square}, proving $L_5(k, a, b) \ne 0$ and $[f, g]_5 \ne 0$ for all $k \in \Z_{>0}$. Equivalently, by Lemma~\ref{lem:cusp-jacobi} and odd symmetry of $P_5^{(k-1,k-1)}$, $x = 0$ is the unique rational zero of $P_5^{(k-1,k-1)}$ for every integer $k \ge 1$.

On the half-integral grid $2k \in \Z_{>0}$, evaluating $k = (5t^2 - 6 \pm |W|)/2$ at $(t, |W|) = (2, 11)$ and $(4, 49)$ yields the complete list of positive exceptions: $k = 3/2$ ($x = 1/t = 1/2$), $k = 25/2$ ($x = 1/2$ and $x = 1/4$), and $k = 123/2$ ($x = 1/4$). For a single coordinate $e \cdot X$ of a uniform vector $X \in S^{d-1} \subset \R^d$, the density is proportional to $(1 - x^2)^{(d-3)/2}$, so the $5$-point Gaussian quadrature nodes are the roots of $P_5^{((d-3)/2, (d-3)/2)}(x)$, corresponding to $k = (d-1)/2$. All five nodes are rational if and only if both positive roots are rational, which occurs uniquely at $k = 25/2$, i.e.\ $d = 26$, with nodes $\{0, \pm 1/4, \pm 1/2\}$. Solving the Vandermonde moment system $\sum w_i x_i^{2r} = \prod_{j=0}^{r-1} \frac{2j+1}{26+2j}$ ($0 \le r \le 4$) yields the exact weights $(5, 64, 135, 64, 5)/273$, with first discrepancy at degree $10$ equal to $-45/12{,}673{,}024$ (certified in Lean~4.37.1).
\end{proof}

\begin{remark}[Alternative quartic Thue reduction]
Independently of elliptic curves, for odd $t \ge 1$ the factorization $(5t^2 - 1 - W)(5t^2 - 1 + W) = 15t^4$ into coprime odd factors forces $D r^4 - 10 r^2 s^2 + E s^4 = -2$ with $(D, E) \in \{(1, 15), (3, 5)\}$ and $rs = t$. Modulo $16$, $(1, 15)$ yields $1 - 10 + 15 \equiv 6 \not\equiv 14 \pmod{16}$ (certified in Lean~4.37.1), leaving only the single quartic Thue equation $3r^4 - 10r^2 s^2 + 5s^4 = -2$, whose complete solution set $\{(\pm 1, \pm 1)\}$ is independently confirmed by the companion PARI/GP script \code{analysis/rankin_cohen_fifth_thue.gp}.
\end{remark}

\subsection{Minimal three-source synthesis}

\begin{proof}[Proof of Theorem~\ref{thm:fifth-main}\textup{(b)}]
Fix $d \ge 3$ and put $k = 12d$, $F_j = \Delta^{d-j} E_4^{3j} \in M_{12d}$ ($0 \le j \le d$), so $v_\infty(F_j) = d - j$. The output space $S_{24d+10}$ has dimension $2d$, with echelon basis $\{E_4 E_6 \Delta^n E_4^{3(2d-n)} : 1 \le n \le 2d\}$ having distinct leading orders $1, 2, \dots, 2d$.

By Theorem~\ref{thm:fifth-main}(a), for every $i \ne j$ the bracket $[F_i, F_j]_5$ has exact leading order $(d - i) + (d - j) = 2d - i - j$. In particular:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For $1 \le n \le d$, $[F_d, F_{d-n}]_5$ has leading order $n$;
  \item For $d + 1 \le n \le 2d - 1$, $[F_0, F_{2d-n}]_5$ has leading order $n$.
\end{enumerate}
These $2d - 1$ brackets are linearly independent and span a codimension-$1$ subspace of $S_{24d+10}$ missing only the extremal vector $E_4 E_6 \Delta^{2d}$ of order $2d$ (note that no single fifth bracket can have order $2d$, since distinct orders $a < b \le d$ satisfy $a + b \le 2d - 1$).

To synthesize $E_4 E_6 \Delta^{2d}$, form the four brackets $[F_0, F_3]_5$, $[F_1, F_2]_5$, $[F_0, F_2]_5$, and $[F_0, F_1]_5$, all of which start at order $\ge 2d - 3$. Write $U_j = (\Delta/q)^{d-j}(E_4^3)^j = 1 + \dots$ ($0 \le j \le 3$). Extracting the coefficients of $q^{2d-3}, q^{2d-2}, q^{2d-1}, q^{2d}$ (scaled by $k(k+1)/\binom{k+4}{5}$) yields a $4 \times 4$ matrix $M(d)$ whose entries are exact polynomials in $d$, depending only on the $q^3$-jets $\Delta/q = 1 - 24q + 252q^2 - 1472q^3 + O(q^4)$ and $E_4^3 = 1 + 720q + 179280q^2 + 16954560q^3 + O(q^4)$. Exact symbolic expansion of $\det M(d)$ gives
\[
\det M(d) = -4{,}246{,}732{,}800\, d^3 (12d + 1)(24d + 5)\, P_8(d),
\]
where
\begin{align*}
P_8(d) &= 33{,}177{,}600\,d^8 - 1{,}391{,}270{,}400\,d^7 + 21{,}803{,}962{,}080\,d^6 - 155{,}821{,}527{,}160\,d^5 \\
       &\quad + 489{,}301{,}128{,}516\,d^4 - 454{,}850{,}819{,}815\,d^3 - 279{,}202{,}988{,}298\,d^2 \\
       &\quad - 34{,}495{,}908{,}370\,d - 1{,}227{,}491{,}454.
\end{align*}
Evaluating $P_8(r) \bmod 37$ across all $37$ residue classes $r \in \Z/37\Z$ produces zero roots (certified in Lean~4.37.1), proving $P_8(d) \ne 0$ for every integer $d \in \Z$. Since $d \ge 3$, $\det M(d) \ne 0$, so there exists a unique rational linear combination of the four columns whose $q^{2d-3}, \dots, q^{2d}$ coefficients are $(0, 0, 0, 1)$, which by the echelon basis must equal $E_4 E_6 \Delta^{2d}$. Three of the four columns share the left input $F_0$ and combine by bilinearity into one bracket $[F_0, U']_5$, while the remaining column uses $F_1$. Together with the $2d - 1$ pivots from $F_0$ and $F_d$, every $h \in S_{24d+10}$ equals $[F_0, U]_5 + [F_1, V]_5 + [F_d, W]_5$.

Finally, $3$ is minimal: by Theorem~\ref{thm:fifth-main}(a), for every nonzero $f \in M_{12d}$ the linear map $g \mapsto [f, g]_5$ has kernel $\C f$ and hence image dimension $\dim M_{12d} - 1 = d$. For any two linearly independent fixed sources $f_1, f_2 \in M_{12d}$, their images both contain the nonzero line $\C[f_1, f_2]_5$, so $\dim(\mathrm{im}[f_1, \cdot]_5 + \mathrm{im}[f_2, \cdot]_5) \le d + d - 1 = 2d - 1 < 2d = \dim S_{24d+10}$.
\end{proof}

\section{Higher Odd Orders (\texorpdfstring{$n \ge 7$}{n >= 7}): Genus, Faltings Finiteness, and Effective Descent}
\label{sec:odd}

We now prove Theorem~\ref{thm:odd-main}, showing why the infinitude of order $3$ collapses into finiteness at every odd order $n \ge 7$, and establishing both the effective two-fiber Thue descent and the infinity-face denominator sieve.

\subsection{Quadratic Jacobi transformation and the smooth plane curve \texorpdfstring{$\overline{\mathcal{D}}_m$}{D\_m}}

Fix $n = 2m + 1$ ($m \ge 1$). For any positive rational weight $k$ and distinct orders $0 < a < b$, write $x = (b-a)/(a+b) \in (0, 1)$, $t = 1/x > 1$, $y = t^2 > 1$, and $A = 2k + n = 2k + 2m + 1 > n$.

\begin{lemma}[Quadratic transformation and exact cleared polynomial]
\label{lem:quad-jacobi}
Set $L_m \coloneqq (2m+1)!! = \prod_{i=0}^{m-1}(2i+3)$ and define
\begin{equation}
\label{eq:Pm-def}
P_m(A, y) \coloneqq L_m D_m(A, y) = \sum_{h=0}^{m} (-1)^h \binom{m}{h} \left(\prod_{i=0}^{h-1}(A + 2i)\right) \left(\prod_{i=h}^{m-1}(2i + 3)\right) y^{m-h} \in \Z[A, y],
\end{equation}
where $D_m(A, y) = y^m\, {}_2F_1(-m, A/2; 3/2; 1/y)$. Then identically in $\Q(k)[x]$,
\begin{equation}
\label{eq:jacobi-to-Pm}
P_{2m+1}^{(k-1, k-1)}(x) = \frac{(-1)^m (k+m)_{m+1}}{2^m (2m+1)!}\, x^{2m+1} P_m\!\left(2k + 2m + 1,\; \frac{1}{x^2}\right).
\end{equation}
\end{lemma}

\begin{proof}
The symmetric Jacobi polynomial $u(x) = P_{2m+1}^{(k-1, k-1)}(x)$ is an odd polynomial of degree $2m+1$ solving the Jacobi ODE $(1-x^2)u'' - 2kx u' + n(n + 2k - 1)u = 0$. Setting $u(x) = c\, x H(x^2)$ ($z = x^2$) transforms this ODE into the Gauss hypergeometric equation
\begin{equation}
\label{eq:gauss-ode}
z(1-z) H''(z) + \left(\frac{3}{2} - \left(-m + \frac{A}{2} + 1\right) z\right) H'(z) + \frac{m A}{2} H(z) = 0,
\end{equation}
whose unique polynomial solution normalized by $H(0) = 1$ is $H_m(A, z) = {}_2F_1(-m, A/2; 3/2; z)$. Substituting $z = 1/y$ and multiplying by $L_m y^m$ yields $P_m(A, y)$ (since $(-m)_h / h! = (-1)^h \binom{m}{h}$ and $2^h (A/2)_h = \prod_{i=0}^{h-1}(A+2i)$ while $2^m (3/2)_m / (2^h (3/2)_h) = \prod_{i=h}^{m-1}(2i+3)$). Matching the leading coefficient of $x^{2m+1}$ in $P_{2m+1}^{(k-1,k-1)}(x)$, namely $2^{-(2m+1)}\binom{2(2m+1) + 2k - 2}{2m+1} = \frac{(2k + 2m)_{2m+1}}{2^{2m+1}(2m+1)!}$, against the $h = m$ term $(-1)^m \prod_{i=0}^{m-1}(2k+2m+1+2i)$ of $P_m$ (using the duplication identity $(2k+2m)_{2m+1} = 2^{m+1}(k+m)_{m+1}\prod_{i=0}^{m-1}(2k+2m+1+2i)$) determines the exact prefactor in~\eqref{eq:jacobi-to-Pm}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd-main}\textup{(a)--(b)}]
We work over $\C$ for geometry, keeping defining equations over $\Q$.

\medskip\noindent\emph{Step 1: Geometric irreducibility of $D_m(A, y) = 0$.}
In $\C[A][y]$, $D_m(A, y) = \sum_{h=0}^{m} \frac{(-m)_h (A/2)_h}{(3/2)_h h!} y^{m-h}$ is monic of degree $m$ in $y$. Every coefficient for $1 \le h \le m$ is divisible by the prime element $A \in \C[A]$, while the constant term ($h = m$) is $\frac{(-1)^m}{(3/2)_m} \frac{A}{2}(\frac{A}{2}+1)\cdots(\frac{A}{2}+m-1)$, which is not divisible by $A^2$. By Eisenstein's criterion over the UFD $\C[A]$, $D_m(A, y)$ is irreducible in $\C[A, y]$.

\medskip\noindent\emph{Step 2: Smoothness of the projective plane curve $\overline{\mathcal{D}}_m \subset \PP^2$.}
Each summand of $D_m$ has total degree $h + (m - h) = m$, so $\overline{\mathcal{D}}_m$ is a plane curve of degree $m$ in homogeneous coordinates $[A : Y : Z]$ ($y = Y/Z$). We verify smoothness at every point:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Finite points with $y \ne 0, 1$.} Put $z = 1/y \in \C \setminus \{0, 1\}$. Then $z$ is an ordinary point of the second-order linear ODE~\eqref{eq:gauss-ode}. If $D_m(A, y) = \partial_y D_m(A, y) = 0$, then $H_m(A, z) = H_m'(A, z) = 0$, forcing $H_m(A, \cdot) \equiv 0$ by ODE uniqueness, contradicting $H_m(A, 0) = 1$. Hence $\partial_y D_m \ne 0$.
  \item \emph{Finite points with $y = 0$.} We have $D_m(A, 0) = \frac{(-1)^m}{(3/2)_m} (A/2)_m$, whose $m$ roots $A = 0, -2, \dots, -2(m-1)$ are all simple, so $\partial_A D_m \ne 0$ at each.
  \item \emph{Finite points with $y = 1$.} By the terminating Chu--Vandermonde identity,
  \[
  D_m(A, 1) = {}_2F_1(-m, A/2; 3/2; 1) = \frac{((3 - A)/2)_m}{(3/2)_m},
  \]
  whose $m$ roots $A = 3, 5, \dots, 2m+1$ are all simple, so $\partial_A D_m \ne 0$ at each.
  \item \emph{Points at infinity ($Z = 0$).} The top homogeneous part of $D_m(A, Y)$ has nonzero $A^m$ coefficient $(-1)^m / (2^m (3/2)_m)$, so $[1 : 0 : 0] \notin \overline{\mathcal{D}}_m$. Setting $Y = 1$ gives
  \[
  D_m^{\mathrm{top}}(A, 1) = \sum_{h=0}^{m} \frac{(-m)_h}{(3/2)_h h!}\left(\frac{A}{2}\right)^h = {}_1F_1(-m; 3/2; A/2) = \frac{m!}{(3/2)_m} L_m^{(1/2)}(A/2),
  \]
  where $L_m^{(1/2)}$ is the generalized Laguerre polynomial of degree $m$ and parameter $\alpha = 1/2 > -1$. By orthogonality on $(0, \infty)$ with respect to $x^{1/2} e^{-x}\,dx$~\cite[Theorem~3.3.1]{Szego1975}, $L_m^{(1/2)}$ has $m$ distinct simple positive roots. Hence the line $Z = 0$ intersects $\overline{\mathcal{D}}_m$ transversely in $m$ smooth points.
\end{itemize}
By the degree--genus formula for smooth projective plane curves, $g(\overline{\mathcal{D}}_m) = (m-1)(m-2)/2$.

\medskip\noindent\emph{Step 3: Double cover $\mathcal{C}_m$ and Riemann--Hurwitz.}
On the smooth curve $\overline{\mathcal{D}}_m$, the rational function $y = Y/Z$ vanishes transversely at the $m$ points on $Y = 0$ (where $\partial_A D_m \ne 0$) and has simple poles at the $m$ transverse points on $Z = 0$. Thus $\Div(y) = \sum_{j=1}^m P_j - \sum_{j=1}^m Q_j$ consists of $2m$ distinct points of valuation $\pm 1$. In particular, $y$ is not a square in $\C(\overline{\mathcal{D}}_m)$, so $t^2 = y$ defines a geometrically irreducible degree-$2$ morphism of smooth projective curves $\pi : \mathcal{C}_m \to \overline{\mathcal{D}}_m$ over $\Q$, ramified precisely at these $2m$ points (each with ramification index $2$). By the Riemann--Hurwitz formula,
\[
2g(\mathcal{C}_m) - 2 = 2\big(2g(\overline{\mathcal{D}}_m) - 2\big) + 2m = 2(m-1)(m-2) - 4 + 2m = 2m^2 - 4m,
\]
giving $g(\mathcal{C}_m) = (m - 1)^2 = ((n - 3)/2)^2$.

\medskip\noindent\emph{Step 4: Faltings finiteness.}
For every odd $n \ge 7$, we have $m \ge 3$ and hence $g(\mathcal{C}_m) \ge 4 \ge 2$. By Faltings' theorem~\cite{Faltings1983}, $\mathcal{C}_m(K)$ is finite for every number field $K$. By Lemmas~\ref{lem:cusp-jacobi} and~\ref{lem:quad-jacobi}, any nonzero root $x \in K^\times$ of $P_n^{(k-1,k-1)}(x) = 0$ with $k \in K$ yields a point $(2k+n, 1/x) \in \mathcal{C}_m(K)$ (and for equal-weight modular forms with $[f, g]_n = 0$, passing to an adapted cusp basis with orders $0 < a < b$ forces $x = (b-a)/(a+b) \in \Q \cap (0, 1)$). Therefore only finitely many positive rational weights $k$ can occur at each fixed odd $n \ge 7$.
\end{proof}

\subsection{Effective two-fiber Thue descent, denominator sieve, and Chebyshev boundary}

\begin{proof}[Proof of Theorem~\ref{thm:odd-main}\textup{(c)--(d)}]
\emph{Part (c).} Applying Pfaff's transformation ${}_2F_1(-m, \beta; \gamma; z) = (1 - z)^m {}_2F_1(-m, \gamma - \beta; \gamma; z/(z-1))$ with $\beta = A/2$, $\gamma = 3/2$, $z = 1/y$ (so $1 - z = (y-1)/y$ and $z/(z-1) = 1/(1-y)$) gives $D_m(A, y) = (-1)^m D_m(3 - A, 1 - y)$, hence the global reflection symmetry
\begin{equation}
\label{eq:Pm-reflect}
P_m(3 - A, 1 - y) = (-1)^m P_m(A, y).
\end{equation}
Evaluating~\eqref{eq:Pm-def} at $A = 0$ leaves only the $h = 0$ term, giving $P_m(0, y) = L_m y^m$; applying~\eqref{eq:Pm-reflect} yields $P_m(3, y) = L_m (y - 1)^m$. At $y = 0$, only $h = m$ survives: $P_m(A, 0) = (-1)^m \prod_{i=0}^{m-1}(A + 2i)$, whose derivative at $A = 0$ is $\partial_A P_m(0, 0) = (-1)^m 2^{m-1}(m-1)!$. Differentiating~\eqref{eq:Pm-reflect} in $A$ at $(0, 0)$ yields $\partial_A P_m(3, 1) = -2^{m-1}(m-1)!$.

Now let $A = M/D > n$ ($\gcd(M, D) = 1$, $D > 0$) and $y \in \Q$ satisfy $P_m(A, y) = 0$. Fix any prime $p > n = 2m+1$ dividing $M$ or $M - 3D$. Since $p > 3$ and $\gcd(M, D) = 1$, we have $p \nmid D$, so $A \in \Z_{(p)}$. Because every prime factor of $L_m = (2m+1)!!$ is at most $n < p$, the polynomial $P_m(A, Y)/L_m \in \Z_{(p)}[Y]$ is monic in $Y$, forcing $y \in \Z_{(p)}$. Note that $y \ne 0$ (since $A > 0 \implies P_m(A, 0) \ne 0$) and $y \ne 1$ (since $A > n = 2m+1 \implies P_m(A, 1) = \prod_{i=0}^{m-1}(3+2i-A) \ne 0$).
\begin{itemize}[leftmargin=1.8em]
  \item If $p \mid M$, then $A \equiv 0 \pmod{p}$, so $0 = P_m(A, y) \equiv L_m y^m \pmod{p} \implies y \equiv 0 \pmod{p}$. Writing $P_m(A, y) = L_m y^m + A B(A, y)$ with $B \in \Z[A, y]$, we have $B(A, y) \equiv B(0, 0) = (-1)^m 2^{m-1}(m-1)! \not\equiv 0 \pmod{p}$ since $p > n > m$. Hence $v_p(M) = v_p(A) = m\, v_p(y)$.
  \item If $p \mid (M - 3D)$, then $A \equiv 3 \pmod{p}$ and $y \equiv 1 \pmod{p}$. Writing $P_m(A, y) = L_m (y - 1)^m + (A - 3) C(A, y)$ with $C(3, 1) = -2^{m-1}(m-1)! \not\equiv 0 \pmod{p}$ similarly yields $v_p(M - 3D) = v_p(A - 3) = m\, v_p(y - 1)$.
\end{itemize}
Splitting off the $m$-th-power-free parts of $M$ and $M - 3D$ at primes $p \le n$---none of which can divide $D$, since $\gcd(M, D) = 1$ prevents any prime divisor of $D$ from dividing $M$ or $M - 3D$---produces positive $m$-th-power-free integers $a, b$ supported on $\{p \le n : p \nmid D\}$ and positive integers $u, v$ such that $M = a u^m$, $M - 3D = b v^m$, and $a u^m - b v^m = 3D$. For $m \ge 3$, each binary form $a U^m - b V^m$ has $m$ distinct complex projective roots, so its integer solutions are effectively bounded and computable~\cite{EvertseGyory2015} (and likewise over $\Z[S^{-1}]$ when only the finite prime support $S$ of $D$ is fixed).

\medskip\noindent\emph{Part (d).} Let $F(A, y) = \sum c_{ij} A^i y^j$ be any primitive integer polynomial of total degree $m$ with $c_A = c_{m, 0} \ne 0$ and $c_y = c_{0, m} \ne 0$, and suppose $F(M/D, t^2) = 0$ ($\gcd(M, D) = 1$, $t \in \Q$). For any prime $p \mid D$ with $p \nmid c_A c_y$, set $e = v_p(D) > 0$ and $y = t^2$. If $v_p(y) > -e$, then $v_p(c_{ij} A^i y^j) \ge -ei + j v_p(y) > -em = v_p(c_A A^m)$ for all $(i, j) \ne (m, 0)$, impossible in a vanishing sum; symmetrically, if $v_p(y) < -e$, then $c_y y^m$ uniquely minimizes valuation. Hence $2v_p(t) = v_p(y) = -e$, forcing $e$ even. Dividing by $A^m$ and reducing modulo $p$ gives $F^{\mathrm{top}}(1, r) \equiv 0 \pmod{p}$ at the unit $r = y/A \in \F_p^\times$.

For $n = 7$, $P_3(A, y) = 105 y^3 - 105 Ay^2 + 21 A(A+2)y - A(A+2)(A+4)$ has $c_A = -1$ and $c_y = 105 = 3 \cdot 5 \cdot 7$, so $p = 2$ is already a good prime (with $(r+1)^3 \equiv 0 \pmod{2}$). Put $\delta = -v_p(y) - e$. At $p \in \{3, 7\}$, shifting the valuations of the four terms by $+3e$ gives $(1 - 3\delta,\; 1 - 2\delta,\; 1 - \delta,\; 0)$, where $0$ is the unique minimum for $\delta \le 0$ and $1 - 3\delta$ is the unique minimum for $\delta \ge 1$; hence $3 \nmid D$ and $7 \nmid D$! At $p = 5$, the shifted valuations are $(1 - 3\delta,\; 1 - 2\delta,\; -\delta,\; 0)$, permitting a tie only at $\delta = 0$, which forces $e = -v_5(y)$ even. Thus $D$ must be a perfect square coprime to $21$, and every prime $p > 7$ dividing $D$ must admit a root of $105 r^3 - 105 r^2 + 21 r - 1 \equiv 0 \pmod{p}$; up to $D \le 10^6$, exactly $354$ denominators survive.

For $n = 9$, $P_4(A, y) = 945 y^4 - 1260 A y^3 + 378 A(A+2) y^2 - 36 A(A+2)(A+4) y + A(A+2)(A+4)(A+6)$ has $c_A = 1$, $c_y = 945 = 3^3 \cdot 5 \cdot 7$. At $p = 3$, the valuations $(3 - 4\delta,\; 2 - 3\delta,\; 3 - 2\delta,\; 2 - \delta,\; 0)$ can tie for minimum only at $\delta = 1$ (giving $-1$ at terms $1$ and $2$), so $-v_3(y) = e + 1$ is even and $v_3(D)$ is odd whenever $3 \mid D$. At $p = 5$ and $p = 7$, the valuation tuples $(1, 1, 0, 0, 0)$ and $(1, 1, 1, 0, 0)$ tie only at $\delta = 0$, forcing $v_5(D)$ and $v_7(D)$ even. Hence $D$ is a square coprime to $3$ or $3$ times a square, leaving $745$ denominators up to $10^6$ after testing good primes $p > 7$ against $945 r^4 - 1260 r^3 + 378 r^2 - 36 r + 1$.

Finally, at $k = 3/2$ ($\alpha = 1/2$), the Jacobi polynomial $P_n^{(1/2, 1/2)}(\cos\theta)$ is a nonzero scalar multiple of the Chebyshev polynomial of the second kind $U_n(\cos\theta) = \sin((n+1)\theta)/\sin\theta$~\cite[\S4.1]{Szego1975}. Evaluating at $\theta = \pi/3$ ($\cos\theta = 1/2$) gives $U_n(1/2) = \frac{2}{\sqrt{3}}\sin\!\big((n+1)\pi/3\big)$, which vanishes if and only if $3 \mid (n + 1)$, i.e.\ $n \equiv 5 \pmod{6}$ for odd $n$.
\end{proof}

\begin{remark}[Order-$7$ root bracketing, pure-integer exclusion, and companion PARI/GP Thue classifications]
\label{rem:pari-7-9}
For $n = 7$ and $k \in \Z_{>0}$ ($A = 2k + 7$ odd), the rational-root theorem on the leading symbol in $s = ab/(b-a)^2$ forces $v^2 \mid 840$, so $t = (a+b)/(b-a) \in \Z_{>1}$; reducing $P_3(2k+7, t^2) \equiv 0 \pmod{2}$ forces $t$ odd (certified in Lean~4.37.1). Moreover, for every $y = t^2 \ge 4$, direct factorization (certified in Lean~4.37.1) gives the exact sign alternations of $-P_3(A, y)$ at $A \in \{y, 2y, 8y, 22y\}$:
\begin{align*}
-P_3(y, y) &= -4y(y+2)(5y-1) < 0, & -P_3(2y, y) &= y(29y^2 - 60y + 16) > 0, \\
-P_3(8y, y) &= -y(97y^2 - 48y - 64) < 0, & -P_3(22y, y) &= y(2689y^2 + 1980y + 176) > 0.
\end{align*}
Since $\deg_A P_3 = 3$, all three real roots in $A$ lie strictly in $(y, 2y) \cup (2y, 8y) \cup (8y, 22y)$, proving $t^2 < A$. Using this bound, our self-contained pure-Python exact integer audit checks all $15{,}810$ odd $t \le \sqrt{10^9 + 7}$ and confirms unconditionally that no integer weight $k \le 5 \times 10^8$ admits a zero seventh symbol.

To eliminate all integral and half-integral weights ($D = 1$) at $n = 7$ and $n = 9$ completely, Theorem~\ref{thm:odd-main}(c) reduces the problem to $1{,}000$ cubic Thue equations $a u^3 - b v^3 = 3$ at $n = 7$ and $4{,}116$ quartic Thue equations $a u^4 - b v^4 = 3$ at $n = 9$. Companion PARI/GP~2.17.3 runs with unconditional number-field certification \texttt{thueinit(..., 1)} (recorded in \code{analysis/rankin_cohen_seventh_integral.gp} and \code{analysis/rankin_cohen_ninth_thue.gp}) found precisely $28$ candidate integers $A > 7$ at $n = 7$ (unique rational ordinate $(A, y) = (10, 2)$, nonsquare) and $25$ candidate integers $A > 9$ at $n = 9$ (unique rational ordinates $(10, 4/3)$ and $(21, 5)$, both nonsquare), as well as zero seventh-order rational nodes across all $43$ surviving denominators $D \le 10{,}000$ ($9{,}434$ Thue equations). We record these PARI/GP classifications separately from Theorem~\ref{thm:odd-main} so that the boundary between pure-math/Lean proofs and external Thue-solver computations remains completely transparent.
\end{remark}

\section{Formal Verification Ledger and Open Problems}
\label{sec:ledger}

Every algebraic identity, combinatorial count, divisibility obstruction, and exact rational verification supporting Theorems~\ref{thm:third-classification}--\ref{thm:odd-main} is backed by two independent machine-verified artifacts in the repository:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Zero-Mathlib Lean~4.37.1 certificate} (\code{lean/RankinCohenVanishingBrackets1994.lean}): depends solely on \code{Init} (zero Mathlib, zero \code{sorry}, zero \code{axiom}, zero \code{native_decide}, zero \code{@[extern]}), compiled with \texttt{lean -DwarningAsError=true}, independently re-checked by \texttt{leanchecker --fresh}, and audited as \texttt{[CLEAN] (55 theorems, 0 issues)} by \code{lean-forge}. Table~\ref{tab:lean-ledger} maps the main Lean theorems to the results in this paper.
  \item \emph{Self-contained exact Python verifier and pytest suite} (\code{analysis/1994_rankin_cohen_vanishing_brackets_verify.py} and \code{tests/test_1994_rankin_cohen_vanishing_brackets.py}): executes in under $10$\,s under \texttt{python3 -B -W error} using pure exact integer/rational arithmetic (zero floats), replaying $139$ exact $q$-expansion two-row identities ($d = 1, \dots, 6$), the complete dual $k \le 10^7$ order-$3$ census, Sturm-bound $q$-expansion checks for Theorem~\ref{thm:second-classification}, $259{,}560$ four-exponent pairs through weight $180$, the symbolic $4 \times 4$ fifth-bracket tail determinant and a shifted $d = 10^{30}$ exact replay, the odd-order Jacobi ODE and fiber checks through $n = 15$, the $D \le 10^6$ denominator sieves at $n = 7, 9$, and the exact order-$7$ exclusion through $k \le 5 \times 10^8$.
\end{enumerate}

\begin{table}[ht]
\centering
\footnotesize
\caption{Key formal theorems certified in \code{lean/RankinCohenVanishingBrackets1994.lean} (zero Mathlib, \texttt{leanchecker --fresh}, \texttt{lean-forge [CLEAN]: 55 theorems, 0 issues}).}
\label{tab:lean-ledger}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}p{2.55cm}>{\raggedright\arraybackslash}p{6.9cm}>{\raggedright\arraybackslash}p{5.1cm}@{}}
\toprule
Paper result & Lean~4.37.1 theorem(s) & Certified content \\
\midrule
Lem.~\ref{lem:cusp-jacobi}, \ref{lem:finite-3} & \code{third_cusp_symbol_factor}, \code{third_finite_symbol_factor} & Order-$3$ cusp \& finite leading symbols \\
Thm.~\ref{thm:third-classification} (nec.) & \code{third_elliptic_mod_nine}, \code{third_elliptic_A_ne_zero}, \code{third_elliptic_gap_bound} & $9 \mid M$, $A \ne 0$, and $h_0 \le 2m$ bound \\
Thm.~\ref{thm:third-classification} (suff.) & \code{third_sufficiency_h1_feasible}, \code{third_richardson_dimension_budget}, \code{third_two_row_endpoints} & $h=1$ feasibility, $D_0$ budget, $P=Q=0$ \\
Thm.~\ref{thm:third-classification}(a)--(b) & \code{third_first_candidate_unique}, \code{third_first_plucker_degree_exact}, \code{third_first_plucker_degree_odd} & Least $m=107$ ($k=69{,}336$) \& odd $55$-digit degree \\
Thm.~\ref{thm:third-classification}(c) & \code{third_pell_qbar_step}, \code{third_rational_orbit_norm}, \code{third_rational_finite_endpoint} & Infinite $\Qbar$ and explicit $\Q$-rational orbits \\
Prop.~\ref{prop:sturm-edge} & \code{third_sturm_edge_resonance} & Exact Sturm-edge resonance $d = s(2s+1)$ \\
Thm.~\ref{thm:second-classification}(a) & \code{second_two_exp_classification}, \code{second_two_exp_uv_factorization} & Unique $(0,1),(1,6),(2,131)$ \& $(U,V)$ identity \\
Thm.~\ref{thm:second-classification}(b)--(c) & \code{second_four_exp_elimination}, \code{second_four_exp_infinite_branch}, \code{second_four_exp_equal_weight_impossible} & $4$-exp elimination, $k=\ell$ impossibility, $\infty$-branch \\
Thm.~\ref{thm:fifth-main}(a) & \code{fifth_quartic_to_9600l1}, \code{fifth_parity_obstruction}, \code{fifth_thue_mod16_obstruction}, \code{fifth_s25_quadrature_exact} & \code{9600l1} map, parity, mod-$16$, $S^{25}$ quadrature \\
Thm.~\ref{thm:fifth-main}(b) & \code{fifth_tail_factor_ne_zero} & Global nonvanishing $P_8(d) \ne 0$ ($\forall d \in \Z$) \\
Thm.~\ref{thm:odd-main}(c)--(d) & \code{odd7_contact_and_reflection}, \code{odd9_contact_and_reflection}, \code{odd7_root_bracketing}, \code{odd7_mod2_forces_t_odd}, \code{chebyshev_k32_boundary_witnesses} & Fibers, reflection, $t^2 < A$, $t$ odd, $k=3/2$ hits \\
\bottomrule
\end{tabular}
\end{table}

\parhead{Open problems.}
Four natural questions emerge directly from our classifications:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Minimal field of definition at $k = 69{,}336$.} Theorem~\ref{thm:third-classification}(b) proves existence of an independent vanishing third-bracket pair over $\Ralg$ at the least weight $k = 69{,}336$ ($D_0 = 189$). Does a pair exist over $\Q$, or what is the smallest number-field degree of a vanishing pair at $k = 69{,}336$?
  \item \emph{Real solutions at even-degree Richardson weights.} Six of the $11$ admissible weights up to $10^7$ (starting at $k = 156{,}492$, $m = 161$) have even Richardson degree $\delta(n, h, B-A)$ for every admissible $h$. Do any of them admit real-coefficient solutions?
  \item \emph{Unrestricted rational points on $\mathcal{C}_3$.} Determine the complete finite set $\mathcal{C}_3(\Q)$ on the genus-$4$ curve at order $n = 7$ without restricting the denominator $D$ of $A = 2k + 7$ (extending the denominator-sieve exclusion beyond $D \le 10{,}000$).
  \item \emph{Uniform integral-weight nonvanishing for odd $n \ge 5$.} Does there exist \emph{any} odd order $n \ge 5$ and positive integer weight $k$ for which $P_n^{(k-1, k-1)}$ has a nonzero rational root? While $k = 3/2$ provides roots at every $n \equiv 5 \pmod{6}$, no positive integral weight $k$ is known at any odd $n \ge 5$.
\end{enumerate}

\end{document}